\documentclass[11pt]{amsart}
\usepackage[letterpaper,margin=1.1in]{geometry}
\usepackage{amssymb,mathtools,microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,decorations.pathmorphing}
\usepackage[hidelinks,pdftitle={Strong cosmic censorship fails for smooth Einstein-Maxwell data with a positive cosmological constant},pdfauthor={Ian D'Ambrosio}]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Sph}{\mathbb S^2}
\newcommand{\eps}{\varepsilon}
\newcommand{\Mx}{\mathcal M}
\newcommand{\Nx}{\mathcal N}
\newcommand{\Lie}{\mathcal L}
\newcommand{\Pot}{\mathcal A}
\newcommand{\Wop}{\mathcal W}
\newcommand{\Gop}{\mathcal G}
\newcommand{\Ham}{\mathcal H}
\newcommand{\U}{\mathcal U}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\Ric}{\operatorname{Ric}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\dv}{\operatorname{div}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\inte}{\operatorname{int}}
\newcommand{\pa}{\partial}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\title[Strong cosmic censorship with a positive cosmological constant]{Strong cosmic censorship fails for smooth\\ Einstein--Maxwell data with a positive cosmological constant}
\author[Ian D'Ambrosio]{Ian D'Ambrosio\\ Nth Research Collective}
\date{26 December 2026}

\begin{document}
\begin{abstract}
Penrose's strong cosmic censorship conjecture says that, for generic initial data, the maximal globally hyperbolic development cannot be extended. Cardoso, Costa, Destounis, Hintz and Jansen (2018) and Dias, Reall and Santos (2018) predicted, from linear perturbations, that the conjecture fails for charged black holes in a universe with a positive cosmological constant. We prove this for the full Einstein--Maxwell equations, without symmetry. For every $\Lambda>0$ and every finite $k\ge2$ there is a nonempty open set of smooth initial data on $S^1\times S^2$ whose maximal developments all extend to the future, with metric and field of class $C^k$, as solutions of the same equations. So the $C^2$ formulation of the conjecture fails for smooth data, and so do the formulation of Christodoulou and the $C^0$ formulation, which demand more. The data are close to those of a Reissner--Nordstr\"om--de Sitter black hole whose three horizons nearly coincide. There the exterior perturbations decay much faster than the surface gravity of the Cauchy horizon can amplify them. The open set depends on $k$. The cases of vacuum, of $\Lambda=0$ and of rough data are not covered.
\end{abstract}
\maketitle

\section{Introduction}\label{intro}

\subsection{The result}
We study the Einstein--Maxwell equations with cosmological constant $\Lambda>0$ for a metric $g$ of signature $(-,+,+,+)$ and a closed two-form $F$ on a four-manifold:
\begin{equation}\label{em}
 \Ric(g)-\Lambda g=2T,\qquad T_{\mu\nu}=F_{\mu\alpha}F_\nu{}^{\alpha}-\tfrac14 g_{\mu\nu}F_{\alpha\beta}F^{\alpha\beta},\qquad dF=0,\qquad \nabla^\mu F_{\mu\nu}=0 .
\end{equation}
Smooth initial data on a three-manifold $\Sigma$ are a Riemannian metric $h$, a symmetric tensor $K$ and fields $E,B$ that satisfy the constraint equations. They have a unique maximal globally hyperbolic development $\Mx$ \cite{CBG,CB}. A \emph{future extension of class $C^k$} of $\Mx$ is a connected Lorentzian manifold with metric and two-form of class $C^k$ that contains $\Mx$ isometrically as a proper open subset, such that some future directed timelike curve leaves $\Mx$. We do not ask that the extension is globally hyperbolic.

\begin{theorem}\label{main}
Let $\Lambda>0$ and let $k\ge2$ be an integer. In the space of smooth Einstein--Maxwell initial data on $\Sigma=S^1\times\Sph$ there is a nonempty open set with the following property. For every datum in this set, the maximal globally hyperbolic development has a future extension of class $C^k$, and the extended metric and two-form solve \eqref{em} everywhere.
\end{theorem}

The set is open already in the $H^{21}$ topology on smooth data. No Killing field, no discrete symmetry and no vanishing of the magnetic flux is assumed. The open set depends on $k$.

\subsection{What this means for the conjecture}
Strong cosmic censorship \cite{Pen} says that the maximal development of generic data is inextendible. The formulations differ in the regularity that an extension must have \cite[Section 1]{DRS}, \cite{VM}.
\begin{itemize}
\item In the $C^2$ formulation no extension with a $C^2$ metric may exist. In the formulation of Christodoulou no extension with a continuous metric and locally square integrable Christoffel symbols may exist. In the $C^0$ formulation no extension with a continuous metric may exist.
\item A nonempty open set of extendible developments contradicts every notion of genericity in which generic sets are dense. An extension as in Theorem \ref{main} is an extension in each of the three classes above. So all three formulations fail for smooth data of the system \eqref{em} with $\Lambda>0$.
\item Dafermos and Shlapentokh-Rothman \cite{DSR} proposed to keep the conjecture for $\Lambda>0$ by allowing rough data. Theorem \ref{main} concerns smooth data and says nothing against this proposal.
\end{itemize}
Theorem \ref{main} does not give extensions of class $C^\infty$, it does not cover the vacuum equations or $\Lambda=0$, and it does not describe all black hole parameters.

\subsection{History}
For $\Lambda>0$ the perturbations of a black hole exterior decay exponentially, and this decay competes with the exponential blueshift at the Cauchy horizon. Cardoso, Costa, Destounis, Hintz and Jansen \cite{CCDHJ} computed the decay rates of linear scalar waves on Reissner--Nordstr\"om--de Sitter black holes and predicted that strong cosmic censorship is violated near extremality. Dias, Reall and Santos \cite{DRS} studied the coupled linear gravitational and electromagnetic perturbations. They found the much stronger violation that Theorem \ref{main} confirms: for suitable black holes, smooth data lead to perturbations that extend through the Cauchy horizon with as many derivatives as one wants. The present paper turns their prediction into a theorem for the nonlinear equations.

\emph{Linear theory.} Hintz and Vasy \cite{HVw} related the regularity of linear waves at the Cauchy horizon to the exterior decay rate. Several preprints of this year and the last concern the decay rates near extremality. Hintz \cite{Hn} found the scalar modes of size comparable to $\kappa_i$, the surface gravity of the inner horizon, when the inner and the event horizon merge. Canli \cite{Ca} shows that in this limit there are no other slowly decaying scalar modes. Coates \cite{Co} studied the coupled Einstein--Maxwell modes when all three horizons merge, which is the regime of this paper. That paper contains the barrier heights $L\pm\sqrt{2L}$ and $4$ that appear in Section \ref{modes}. It shows that for each fixed angular momentum no mode stays at a bounded multiple of the surface gravity. A later paper \cite{Co2} gives a formula for the decay rate of these modes, derived at leading order and supported by numerics. In this formula the quotient of the decay rate and $\kappa_i$ is unbounded in the regime that we use. The paper names as an open step a proof that no mode decays more slowly, uniformly in the angular momentum. Proposition \ref{phys} proves a uniform bound of the same order, without the constant of the formula. Such a bound also follows from known theorems on waves with normally hyperbolic trapping \cite{Va,Dy,HVq}, by a short argument that we give in Remark \ref{known}. For one fixed de Sitter--Schwarzschild black hole and large angular momentum, strips without resonances were found by S\'a Barreto and Zworski \cite{SBZ} and by Bony and H\"afner \cite{BH}. For scalar waves in this regime see Coates \cite{Co3} and Gwak \cite{Gw}. Perreault \cite{Pe1,Pe2} gave computer-assisted proofs of a strip without modes, of width $\frac45\kappa_i$ for scalar waves and $\frac35\kappa_i$ for the coupled equations with $l\ge2$, on explicit open sets of parameters. Earlier certified computations treat scalar waves on one black hole \cite{Ne} and single modes of the coupled equations \cite{Ga}. For rotating charged black holes there are numerical results of Davey, Dias and Sola Gil \cite{DDS} for scalar waves and of Sarkar et al.\ \cite{Sa} for the coupled equations. For an arbitrary finite regularity in the nonlinear problem we need a strip whose width is a large multiple of $\kappa_i$, uniformly in the angular momentum, and which includes $l=1$ and $l=0$. Propositions \ref{phys} and \ref{fast} provide it.

\emph{Nonlinear theory.} In spherical symmetry with a scalar field and $\Lambda>0$, Costa, Gir\~ao, Nat\'ario and Silva \cite{CGNS} and Rossetti \cite{Ros} constructed extensions with square integrable Christoffel symbols, under assumptions on the decay along the event horizon. Luna et al.\ \cite{LZCCN} studied the scalar field model numerically. Dafermos and Luk \cite{DL} proved the $C^0$ stability of the Kerr Cauchy horizon without symmetry, from data in the black hole interior. They also described the case $\Lambda>0$ \cite[Section 1.6]{DL}. For the vacuum equations, an extension of their theorem to $\Lambda>0$, combined with \cite{HV}, would disprove the $C^0$ formulation. For the Einstein--Maxwell equations, they pointed to the stability theorem of \cite{H}: with sufficiently sharp decay rates one could hope to disprove the formulation of Christodoulou. The present paper follows this second route, for black holes near the triple horizon. The nonlinear stability of the exterior of slowly rotating Kerr--Newman--de Sitter black holes is a theorem of Hintz \cite{H}, which builds on Hintz and Vasy \cite{HV}. We use it here. We found no earlier statement of Theorem \ref{main}, and no earlier theorem that describes the Cauchy horizon inside a black hole for nonlinear equations with $\Lambda>0$ without a symmetry assumption.

\subsection{The idea}
Take a charged black hole with inner, event and cosmological horizons at
\[
 r_i=1-\delta\eps,\qquad r_e=1,\qquad r_c=1+\eps .
\]
On the time scale $\eps^{-2}$ the exterior has a limit as $\eps\to0$. In this limit two numbers compete.
\begin{itemize}
\item The surface gravity of the inner horizon, which is the rate of the blueshift, is about $\frac13\delta\eps^2$.
\item The exterior perturbations decay at least like $e^{-c\eps^2t}$ with $c>0$ \emph{independent of $\delta$}, after a change of gauge.
\end{itemize}
So the quotient of the two rates is at least a constant times $1/\delta$, which is as large as we want. A solution that decays much faster than the blueshift amplifies it stays regular up to the Cauchy horizon.

The second statement fails for a scalar field, because a spherically symmetric scalar wave sees no barrier. But a gravitational or electromagnetic wave has angular momentum. Its radial equation contains a potential of height at least a constant times $1/\eps$ in the rescaled variables, and such a barrier has no resonances near the real axis. This principle is well known, and so is the fact that the polar dipole has only one physical degree of freedom. We give short proofs in the form that we need, and we say in Remark \ref{known} and in Section \ref{dipole} how they relate to the literature. The rest of the paper carries the decay over to the nonlinear equations and across the Cauchy horizon.

\subsection{Plan of the proof}
Figure \ref{fig:global} shows the regions.
\begin{enumerate}
\item Section \ref{holes} fixes the black holes. Section \ref{barrier} proves the barrier lemma, by one integral identity on a path in the complex plane.
\item Section \ref{modes} shows that all modes of the linearized equations with $-c\eps^2\le\im\sigma\le0$, $\sigma\ne0$, are pure gauge. The polar dipole needs a separate argument, since one of its two radial equations has no barrier. This equation describes only a change of gauge \cite{KI,DF}.
\item Section \ref{exterior} passes from modes to the nonlinear solution. Hintz's theorem gives some positive decay rate. We raise this rate to $c\eps^2$ in finitely many steps, each with a change of gauge.
\item Section \ref{interior} solves the equations in the black hole interior from the infinite past of a strip around the inner horizon. In rescaled coordinates all constants are universal, because the black holes converge to the flat product $\R^{1,1}\times\Sph$. The true domain of dependence ends at a null hypersurface close to the stationary inner horizon.
\item The solution of Section \ref{interior} is regular across this hypersurface, but beyond it only solves gauge-fixed equations. Section \ref{across} replaces it by a solution of \eqref{em}, by continuing the constraint equations.
\item Section \ref{global} places all regions in the maximal development and shows that points close to the null hypersurface leave every compact set of it. Then the extension can be glued on.
\end{enumerate}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.92,>=Stealth]
 \fill[blue!7] (0,0)--(-3.3,-3.3)--(-3.0,-3.62) .. controls (-1,-4.0) and (1,-4.0) .. (3.0,-3.62)--(3.3,-3.3)--cycle;
 \fill[blue!7] (0,0)--(-3.3,-3.3)--(-3.62,-2.75)--(-3.4,-2.1)--cycle;
 \fill[orange!14] (0,0)--(-3.4,-2.1)--(-3.4,0.9)--cycle;
 \fill[green!14] (0,0)--(-3.4,0.9)--(-3.0,3.0)--cycle;
 \draw[dashed] (0,0)--(-3.3,-3.3);
 \node at (-1.4,-3.0) {\small event horizon};
 \draw[dashed] (0,0)--(3.3,-3.3);
 \node[right] at (2.0,-1.75) {\small cosmological horizon};
 \draw[thick] (0,0)--(-3.4,-2.1) node[left] {$\Sigma_A$};
 \draw[thick] (0,0)--(-3.4,0.9) node[left] {$\Sigma_q$};
 \draw[very thick,red!75!black] (0,0)--(-3.0,3.0) node[left] {$q=\beta(s,\vartheta)$};
 \draw[thick] (-4.4,-3.3) .. controls (-2.6,-4.05) and (2.6,-4.05) .. (4.4,-3.3) node[right] {$\Sigma$};
 \draw[thick,densely dotted] (0.35,-3.86) .. controls (0.35,-2) and (0.05,-1) .. (0,0);
 \node at (0.72,-2.75) {$\gamma$};
 \draw[fill=red!12,draw=red!75!black,fill opacity=0.55] (-1.75,1.75) circle (0.52);
 \node at (-0.72,2.25) {$\mathbb B$};
 \node at (1.35,-2.95) {$\Nx_1$};
 \node at (-2.65,-0.55) {$\Nx_2$};
 \node at (-2.75,1.45) {$\Nx_3$};
 \filldraw (0,0) circle (0.045) node[right] {\small $t_*=\infty$};
\end{tikzpicture}
\caption{The regions of the proof. The exterior slab $\Nx_1$ comes from the data on $\Sigma$. The regions $\Nx_2$ and $\Nx_3$ are developments of the data on the spacelike faces $\Sigma_A$ and $\Sigma_q$. The null hypersurface $q=\beta$ bounds $\Nx_3$. The extension is glued to $\Mx$ along the part of the ball $\mathbb B$ below this hypersurface.}\label{fig:global}
\end{figure}

\subsection{Order of the constants}\label{order}
We choose, in this order: the regularity $j=k+11$; the number $N_j$ of Section \ref{interior}, which depends only on $j$; the ratio $\delta$, so small that $c\eps^2/\kappa_i>N_j$; the size $\eps$, small depending on $\delta$; and last the neighborhood of the reference data. We never need a uniform nonlinear stability theorem as the horizons approach each other.

The main constants are the following. The barrier gives $c_0$ (Lemma \ref{bar}), the trapped set gives $c_1$ (Lemma \ref{strip}), and $c=\frac12\min(c_0,c_1)$. The surface gravity of the inner horizon is $\kappa_i$. The quotient $N=c\eps^2/\kappa_i$ is the decay exponent in the coordinates of Section \ref{interior}, and $N_j$ is the value that it must exceed.

A constant is \emph{universal} if it does not depend on $\delta$, $\eps$ or the angular momentum. We write $C_\delta,c_\delta>0$ for constants that may depend on $\delta$, and they may change from line to line.

\section{Three nearby horizons}\label{holes}

Let $0<\delta\le\frac14$ and let $\eps>0$ be small. Put $r_n=-(r_i+r_e+r_c)$ and
\begin{equation}\label{mu}
 \mu(r)=\frac{\Lambda}{3r^2}(r-r_i)(r-r_e)(r_c-r)(r-r_n)=1-\frac{2M}r+\frac{Q^2}{r^2}-\frac{\Lambda r^2}{3} .
\end{equation}
Since the four roots have sum zero, comparing coefficients gives unique positive $\Lambda,M,Q^2$. They are smooth functions of $\eps$ and $\delta\eps$, and as $\eps\to0$
\begin{equation}\label{limits}
 \Lambda=\tfrac12+O(\eps),\qquad M=\tfrac23+O(\eps),\qquad Q^2=\tfrac12+O(\eps) .
\end{equation}
A constant rescaling of length gives any prescribed $\Lambda>0$. It maps solutions to solutions, and it multiplies all rates by the same factor. So we work with \eqref{mu}. The Reissner--Nordstr\"om--de Sitter solution is
\begin{equation}\label{rnds}
 g=-\mu\,dt^2+\mu^{-1}dr^2+r^2g_{\Sph},\qquad F=d(-Qr^{-1}dt) .
\end{equation}
It is static for $r_e<r<r_c$. We rescale the radius by $r=1+\eps y$. Then
\begin{equation}\label{W}
 \mu=\eps^3W(y),\qquad W(y)=G(y)\,y(y+\delta)(1-y),\qquad G=\frac{\Lambda(r-r_n)}{3r^2}=\tfrac23+O(\eps),
\end{equation}
and $G$ is holomorphic near $[0,1]$. The surface gravity of the inner horizon is
\begin{equation}\label{kappa}
 \kappa_i=\tfrac12|\mu'(r_i)|=\tfrac12\eps^2|W'(-\delta)|=\eps^2\,\delta(1+\delta)\bigl(\tfrac13+O(\eps)\bigr) .
\end{equation}
The tortoise coordinate is defined by $dr_*/dr=1/\mu$. The rescaled variable
\begin{equation}\label{x}
 x=\eps^2r_*\qquad\text{satisfies}\qquad \frac{dy}{dx}=W(y),
\end{equation}
and it maps the static interval $0<y<1$ onto $\R$. A wave $e^{-i\sigma t}u(r)$ has the rescaled frequency $\lambda=\sigma/\eps^2$.

These parameters are non-degenerate in the sense of \cite[Definition 3.1]{H}: the two largest roots are simple, and $\mu/r^2$ has exactly one critical point between them, which is a non-degenerate maximum. To see the second fact, note that the logarithmic derivative of $W/r^2$ is
\[
 \frac1y+\frac1{y+\delta}-\frac1{1-y}+O(\eps),
\]
and that it decreases strictly from $+\infty$ to $-\infty$, since the derivative of the first three terms is at most $-8$.

\section{No slow waves behind a high barrier}\label{barrier}

Let $\mathcal D\subset\C$ be a fixed neighborhood of $[0,1]$. In this section $G$ and $U$ are holomorphic functions on $\mathcal D$, real on the real axis, with
\begin{equation}\label{admissible}
 |G-\tfrac23|\le\varrho,\qquad |U-1|\le\varrho ,
\end{equation}
where $\varrho>0$ is a small universal constant. Let $y(x)$ solve $y'=W(y)=G\,y(y+\delta)(1-y)$ on $\R$ with values in $(0,1)$, and let
\[
 V(x)=(WU)(y(x)) .
\]
We consider the equation
\begin{equation}\label{sch}
 -u''+A\,V(x)\,u=\lambda^2u,\qquad x\in\R,
\end{equation}
with a large number $A$. A solution is \emph{outgoing} if $e^{-i\lambda|x|}u(x)$, as a function of $y$, extends smoothly to $y=0$ and to $y=1$.

\begin{lemma}\label{bar}
There is a universal constant $c_0>0$, and for each $\delta\in(0,\frac14]$ there is a number $A_0(\delta)$, such that for $A\ge A_0(\delta)$ and all $G,U$ as above, equation \eqref{sch} has no nonzero outgoing solution with $-c_0\le\im\lambda\le0$.
\end{lemma}

The point is that $c_0$ does not depend on $\delta$. As $\delta\to0$ the left tail of $V$ becomes long: it decays like $e^{-a|x|}$ with $a$ about $\frac23\delta$. Only the shape of $V$ near its maximum enters in $c_0$. The tails enter in $A_0(\delta)$.

\begin{remark}\label{known}
Lemma \ref{bar} can be deduced from the theory of waves with normally hyperbolic trapping. Fix $\delta$. Every $A\ge1$ has the form $A=(k/R)^2$ with an integer $k$ and $1\le R\le2$: take $k=\lceil\sqrt A\,\rceil$. For $\mathsf w=(G,U,R)$ let
\[
 L_{\mathsf w}=-W^{-1}\pa_t^2+\pa_yW\pa_y+R^{-2}U\pa_\varphi^2\qquad\text{on }\R_t\times(0,1)_y\times S^1_\varphi .
\]
This operator is symmetric for $dt\,dy\,d\varphi$. Its principal part is the wave operator of the metric $-W\,dt^2+W^{-1}dy^2+R^2U^{-1}d\varphi^2$. The function $e^{-i\lambda t+ik\varphi}u$ is in its kernel if and only if $u$ solves \eqref{sch}. In a time coordinate that is regular at the horizons $y=0$ and $y=1$, the metric and $L_{\mathsf w}$ extend smoothly across them, and $u$ is outgoing if and only if $e^{-i\lambda t+ik\varphi}u$ is smooth there, so that it is a resonant state of $L_{\mathsf w}$. As on a de Sitter--Schwarzschild black hole, both horizons are non-degenerate, and the only trapped null geodesics are the ones over the maximum of $V$, by fact (a) below. There the minimal expansion rate is $\nu=(-V''/2V)^{1/2}\ge(m_0/2)^{1/2}$. Let $c_0<\frac12(m_0/2)^{1/2}$.

\emph{High frequencies.} By results of Vasy \cite[Section 2]{Va} and Dyatlov \cite[Theorem 1]{Dy} there is a number $C$ such that $L_{\mathsf w}$ has no resonances with $-c_0\le\im\lambda\le0$ and $|\re\lambda|\ge C$. The constant can be chosen uniformly for the parameters $\mathsf w$, which vary in a compact set \cite[Section 4.4]{HVq}, \cite[Section 5.1.2]{HV}.

\emph{Bounded frequencies.} Let $|\re\lambda|\le C$. On a slab that reaches a little beyond both horizons, the estimates of \cite[Section 2.6]{Va}, in the form \cite[(5.26)]{HV}, give $\|f\|_{H^s}\le C'\|f\|_{H^{s'}}$ for all resonant states $f$, for certain $s>s'$ that depend on $\delta$. They are stable under small changes of the coefficients \cite[Section 2.7]{Va}, so $C'$ is uniform on the compact set of parameters. For $f=e^{ik\varphi}u(y)$ the left side is at least $|k|^{s-s'}$ times the norm on the right, up to a constant factor. So $k$ is bounded by a number that depends only on $\delta$.

Hence there are no outgoing solutions with $-c_0\le\im\lambda\le0$ if $A$ is large. We give a direct proof, which needs only an integration by parts.
\end{remark}

\subsection*{The barrier}
We use the following facts on $V$. Write $V_\pm(x)=V(\pm x)$ for $x>0$.

\emph{(a) The top.} The logarithmic derivative of $WU$ in $y$ is strictly decreasing from $+\infty$ to $-\infty$, by the computation at the end of Section \ref{holes}, if $\varrho$ is small. So $V$ has one critical point, a maximum. It lies at a distance from $\{0,1\}$ that is bounded below uniformly in $\delta$, and we translate $x$ so that it is at $x=0$. Then $0<V\le1$, and $-V''(0)\ge m_0$ with a universal $m_0>0$. By analytic dependence of solutions of $y'=W(y)$, there are universal $\ell_0,\alpha_0\in(0,1)$ such that $V$ is holomorphic and bounded in $|z|<2\ell_0$, and
\begin{equation}\label{top}
 -\im V_\pm(x+ih)\ge\tfrac12m_0\,hx\qquad\text{for }0\le x\le\ell_0,\ 0\le h\le\alpha_0x .
\end{equation}
Indeed $-V_\pm'(x)\ge\frac34m_0x$ for $x\le\ell_0$, and $\im V_\pm(x+ih)=hV_\pm'(x)+O(h^3)$ since $V$ is real on $\R$.

\emph{(b) The tails.} Fix $\delta$. The set of pairs $(G,U)$ in \eqref{admissible} is compact for uniform convergence on compact subsets of $\mathcal D$. So the constants below depend on $\delta$ only. Since $W$ has a simple zero at each end, $e^{-a|x|}$ is a holomorphic function of $y$ with a simple zero there, where $a=a_\pm$ is the value of $|W'|$ at that end. Hence there is $R\ge\ell_0$ with
\begin{equation}\label{tail}
 V_\pm(z)=\sum_{n\ge1}v_ne^{-anz},\qquad \tfrac12v_1e^{-a\re z}\le|V_\pm(z)|\le2v_1e^{-a\re z}\qquad(\re z\ge R),
\end{equation}
where $v_1>0$ and $v_n$ depend on the end.

\emph{(c) Between.} There are $h_\delta,c_\delta>0$ such that $V$ is holomorphic for $|\im z|\le h_\delta$ and
\begin{equation}\label{middle}
 -\im V_\pm(x+ih)\ge c_\delta\,hV_\pm(x),\qquad |V_\pm(x+ih)|\le2V_\pm(x)\qquad(x\ge\ell_0,\ 0\le h\le h_\delta) .
\end{equation}
On compact intervals this follows from $V_\pm'<0$ by Taylor expansion, and for large $x$ from \eqref{tail}.

\subsection*{The identity}
An outgoing solution has the form $u=e^{i\lambda|x|}v(e^{-a|x|})$ near each end, with $v$ holomorphic near $0$: the equation for $v$ has a regular singular point at $0$ with analytic coefficients, and a smooth solution of such an equation is analytic. So $u$ continues holomorphically along the paths
\[
 z=x+i\theta(x),\qquad \theta(0)=0,\quad\theta\text{ nondecreasing},
\]
that we use below. Put $w(x)=u(x+i\theta(x))$ and $D=1+i\theta'$. Then
\[
 -(D^{-1}w')'+D(AV-\lambda^2)w=0 .
\]
Write $\lambda=\omega-i\eta$ with $0\le\eta\le c_0$. By the symmetry $u\mapsto\bar u$, $\lambda\mapsto-\bar\lambda$ we may assume $\omega\ge0$. Let $p(x)$ be a real function. Multiply by $(1-ip)\bar w$, integrate by parts and take minus the imaginary part. If $w,w'$ decay exponentially, the result is
\begin{equation}\label{identity}
 0\ \ge\ \int_\R\Bigl(\tfrac12Y|w'|^2+\Bigl(J-\frac{p'^2}{2Y}\Bigr)|w|^2\Bigr)dx,
\end{equation}
where
\begin{equation}\label{PJ}
 Y=\frac{\theta'+p}{1+\theta'^2},\qquad
 J=-(1+p\theta')(A\im V+2\omega\eta)+(\theta'-p)(\omega^2-\eta^2-A\re V),
\end{equation}
$V$ is taken at $x+i\theta(x)$, and we require $Y\ge0$, and $Y>0$ where $p'\ne0$ (the quotient is zero where $p'=0$). In fact the exact identity contains the term $\int\re(p'D^{-1}w'\bar w)$, which we have estimated by $\frac12Y|w'|^2+\frac{p'^2}{2Y}|w|^2$. To exclude $w\neq0$ we look for a path and a weight $p$ that make the integrand positive. A similar identity, with a weight on a complex path in the tortoise coordinate, is used in \cite{Ne} for scalar waves on one black hole, together with interval arithmetic. See also \cite{Pe1}.

\begin{proof}[Proof of Lemma \ref{bar}]
We fix $\delta$ and argue by contradiction: suppose there are outgoing solutions $u\neq0$ for a sequence $A\to\infty$ with admissible $G,U$ and $\lambda=\omega-i\eta$ in the strip. After passing to a subsequence, one of three cases holds.

\smallskip
\emph{Case 1: $\omega\to\infty$ and $\omega^2\ge8A$.} The energy is above the barrier, and we rotate the path. Take $\theta=\tau x$ and $p=0$ with a small slope $\tau=\tau(\delta)>0$. For small $\tau$ we have $|V|\le2$ on this path, so $A|V|\le\omega^2/4$. For $|x|\le h_\delta/\tau$ we have $-\im V\ge0$ by \eqref{top} and \eqref{middle}. For $|x|\ge h_\delta/\tau$ we have $A|\im V|\le\frac{\omega^2}8\cdot2v_1e^{-ah_\delta/\tau}\le\frac18\tau\omega^2$ if $\tau$ is small. Hence
\[
 J\ \ge\ \tau\bigl(\tfrac34\omega^2-\eta^2\bigr)-\tfrac18\tau\omega^2-2\omega\eta\ \ge\ \tfrac12\tau\omega^2-2\omega\eta-\tau\eta^2>0
\]
for large $\omega$, and $Y>0$. Since $|w|\le Ce^{(\eta-\omega\tau)|x|}$ and $\omega\tau>\eta$, the function $w$ decays, and so does $w'$. This contradicts \eqref{identity}.

\smallskip
\emph{Case 2: $\omega\to\infty$ and $\omega^2\le8A$.} We push the path into the complex plane only slightly (Figure \ref{fig:path}). Let $\alpha=\alpha_0$. Choose $\ell\le\frac12\ell_0$, depending on $\delta$, with $\ell\le\frac14h_\delta$. Let $0\le\chi\le1$ be a smooth even function, nonincreasing in $|x|$, with $\chi=1$ on $|x|\le\ell$ and $\chi=0$ for $|x|\ge2\ell$. At each end choose $X\ge R$ by
\[
 V_\pm(X)=\min\{V_\pm(R),\ \omega^2/(200A)\} .
\]
So $c_\delta\omega^2\le AV_\pm(X)\le\omega^2/200$. The path is given by $\theta(0)=0$ and, for $x\ge0$ (and correspondingly for $x\leq 0$),
\[
 \theta'=\alpha\chi^2\ (0\le x\le2\ell),\qquad \theta'=0\ (2\ell\le x\le X),\qquad \theta'=\tau\chi_1(x-X)\ (x\ge X),
\]
where $\chi_1$ is smooth and nondecreasing from $0$ on $(-\infty,0]$ to $1$ on $[1,\infty)$, and $\tau=\tau(\delta)$ is small. The weight is $p=\theta'$ for $|x|\le2\ell$ and $p=0$ otherwise. The height of the plateau is $h_0=\theta(2\ell)\in[\alpha\ell,2\alpha\ell]$, so $h_0\le\frac12h_\delta$. As in Case 1, $w$ decays for large $\omega$.

\emph{The center, $|x|\le2\ell$.} Here $\theta'=p$, so the second term of $J$ is absent. Since $\chi$ is nonincreasing, $\theta(x)\ge\alpha\chi^2x$, and $\theta(x)\ge\alpha\ell$ for $x\ge\ell$. By \eqref{top},
\[
 J\ \ge\ \tfrac12Am_0\,|\theta x|-4\omega\eta\ \ge\ \tfrac14Am_0\alpha\chi^2x^2+\tfrac14Am_0\alpha\ell^2\,1_{\{|x|\ge\ell\}}-4\omega\eta .
\]
Moreover $Y\ge\alpha\chi^2$ and $p'^2/(2Y)\le2\alpha\chi'^2\le C_\delta1_{\{|x|\ge\ell\}}$. From $|w'+\sqrt{Am_0}\,xw|^2\ge0$ we get
\begin{equation}\label{osc}
 \int\chi^2\bigl(|w'|^2+Am_0x^2|w|^2\bigr)\ \ge\ \sqrt{Am_0}\int(\chi^2x)'|w|^2 .
\end{equation}
Here $(\chi^2x)'=1$ for $|x|\le\ell$ and $(\chi^2x)'\ge-C_\delta$ for $\ell\le|x|\le2\ell$. Therefore the part $|x|\le2\ell$ of the integral \eqref{identity} is at least
\[
 \int_{|x|\le\ell}\Bigl(\frac\alpha4\sqrt{Am_0}-4\omega\eta\Bigr)|w|^2+\int_{\ell\le|x|\le2\ell}\Bigl(\frac{Am_0\alpha\ell^2}4-C_\delta\sqrt A-C_\delta-4\omega\eta\Bigr)|w|^2 .
\]
Now $4\omega\eta\le4\sqrt{8A}\,c_0$. We fix the constant of the lemma as
\[
 c_0=\alpha\sqrt{m_0}/50 .
\]
It is universal. Then both brackets are positive for large $A$.

\emph{The plateau, $2\ell\le|x|\le X$.} Here $Y=0$ and $J=-A\im V-2\omega\eta$. By \eqref{top} for $|x|\le\ell_0$ and \eqref{middle} for $|x|\ge\ell_0$ we have $-A\im V\ge c_\delta\min\{A,AV_\pm(X)\}\ge c_\delta\omega^2$. So $J>0$ for large $\omega$.

\emph{The ends, $|x|\ge X$.} By \eqref{tail}, $A|V|\le4AV_\pm(X)e^{-a(|x|-X)}\le\frac1{50}\omega^2e^{-a(|x|-X)}$ at every height. So the second term of $J$ is at least $\frac12\theta'\omega^2$ for large $\omega$. If $|\theta|\le h_\delta$, then $-A\im V\ge c_\delta h_0AV_\pm(|x|)\geq 0$ by \eqref{middle}. For $|x|\le X+1$ this is at least $c_\delta\omega^2$, and for $|x|\ge X+1$ we have $\theta'=\tau$. So $J>0$ in both cases. If $|\theta|>h_\delta$, then $|x|-X\ge h_\delta/(2\tau)\ge1$, so $\theta'=\tau$ and $A|\im V|\le\frac1{50}\omega^2e^{-ah_\delta/(2\tau)}\le\frac14\tau\omega^2$ for small $\tau$. Again $J>0$.

So the integral in \eqref{identity} is positive unless $w=0$, which is a contradiction.

\smallskip
\emph{Case 3: $\omega$ stays bounded.} Pass to a subsequence with $\lambda\to\lambda_\infty$ and convergent $G,U$. Work at one end, and write $u(x)$ for $u(\pm x)$, $x>0$. In the variable
\[
 \zeta=\frac{Av_1}{a^2}e^{-ax}\qquad\text{equation \eqref{sch} becomes}\qquad (\zeta\pa_\zeta)^2u=\Bigl(\zeta+O(\zeta^2/A)+\frac{\nu^2}4\Bigr)u,\quad \nu=-\frac{2i\lambda}a ,
\]
by \eqref{tail}. It holds for complex $\zeta$ with $0<|\zeta|\le c_\delta A$. Outgoing means $u=\zeta^{\nu/2}\tilde v(\zeta)$ with $\tilde v$ holomorphic at $0$. So one turn around $\zeta=0$ multiplies $u$ by $e^{i\pi\nu}$. We normalize $u$ and $\pa_\zeta u$ at one point and let $A\to\infty$. A subsequence converges, locally uniformly on the universal cover of $\C\setminus0$, to a nonzero solution of the limit equation
\[
 (\zeta\pa_\zeta)^2u=\bigl(\zeta+\tfrac14\nu^2\bigr)u ,
\]
now with $\nu=-2i\lambda_\infty/a$, that one turn still multiplies by $e^{i\pi\nu}$. The solutions are combinations of the modified Bessel functions $I_\nu(2\sqrt\zeta)$ and $K_\nu(2\sqrt\zeta)$, and one turn maps
\begin{equation}\label{monodromy}
 I_\nu\mapsto e^{i\pi\nu}I_\nu,\qquad K_\nu\mapsto e^{-i\pi\nu}K_\nu-i\pi I_\nu
\end{equation}
\cite[10.34.1, 10.34.2]{DLMF}. Because of the term $-i\pi I_\nu$, the only eigenvectors with eigenvalue $e^{i\pi\nu}$ are the multiples of $I_\nu$. This holds for \emph{every} complex $\nu$, also for integers. So the limit is a multiple of $I_\nu(2\sqrt\zeta)$, which grows like $\zeta^{-1/4}e^{2\sqrt\zeta}$ along $\zeta>0$, together with its derivative \cite[10.40]{DLMF}.

Choose $Z$ so large that $a^2Z>\re\lambda_\infty^2+1$ and that $|I_\nu(2\sqrt\zeta)|^2$ has positive derivative at $\zeta=Z$, for both ends. For large $A$ the function $|u|^2$ then has positive $\zeta$-derivative at $\zeta=Z$. In the variable $x\in\R$ this means that $|u|^2$ increases at a point $x_-<0$ and decreases at a point $x_+>0$. Between these points $AV\ge\re\lambda^2$, because $V$ is monotone on each side of its maximum. But then
\[
 (|u|^2)''=2|u'|^2+2\bigl(AV-\re\lambda^2\bigr)|u|^2\ge0
\]
on $[x_-,x_+]$, so $(|u|^2)'$ cannot fall from a positive to a negative value. This contradiction ends the proof.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.0,>=Stealth]
 \draw[->] (-6.4,0)--(6.6,0) node[right] {\small $x$};
 \draw[gray,thick,domain=-6.2:6.2,samples=120,smooth] plot (\x,{1.75*exp(-0.09*\x*\x)});
 \node[gray] at (1.95,1.75) {\small $AV$};
 \draw[blue!70!black,very thick] (-6.2,-1.25)--(-4.3,-0.62) .. controls (-4.05,-0.54) and (-3.9,-0.5) .. (-3.6,-0.5)--(-0.95,-0.5) .. controls (-0.6,-0.5) and (-0.4,-0.33) .. (0,0) .. controls (0.4,0.33) and (0.6,0.5) .. (0.95,0.5)--(3.6,0.5) .. controls (3.9,0.5) and (4.05,0.54) .. (4.3,0.62)--(6.2,1.25);
 \node[blue!70!black] at (5.15,1.25) {\small $\theta(x)$};
 \foreach \p/\t in {-3.6/{$-X$},-0.95/{$-2\ell$},0.95/{$2\ell$},3.6/{$X$}} {\draw (\p,0.07)--(\p,-0.07);}
 \node[below] at (3.6,-0.05) {\small $X$};
 \node[below] at (0.95,-0.05) {\small $2\ell$};
 \node[above] at (-3.6,0.05) {\small $-X$};
 \node[above] at (-0.95,0.02) {\small $-2\ell$};
\end{tikzpicture}
\caption{The path $z=x+i\theta(x)$ in Case 2 (not to scale). Near the maximum the path is tilted, and the harmonic oscillator bound \eqref{osc} gives a gain of order $A^{1/2}$. On the plateau the negative imaginary part of the barrier gives the gain. In the ends, where $AV\ll\omega^2$, the path is tilted again.}\label{fig:path}
\end{figure}

\section{The physical modes}\label{modes}

Let $P$ be the linearization of \eqref{em} at the solution \eqref{rnds}, acting on perturbations $(\dot g,\dot A)$ of the metric and the potential. For a vector field $X$ and a function $\chi$ the perturbation
\begin{equation}\label{gauge}
 D(X,\chi)=(\Lie_Xg,\ \iota_XF+d\chi)
\end{equation}
is \emph{pure gauge}, and $PD=0$. As in \cite[Section 3]{H} we work on a slab $r_e-\varrho_0\le r\le r_c+\varrho_0$ that reaches a little beyond the future event horizon and the future cosmological horizon. Its time function $t_*$ is equal to $t+r_*$ near $r_e$ and $t-r_*$ near $r_c$, up to smooth functions of $r$. A \emph{mode} of frequency $\sigma\in\C$ is $e^{-i\sigma t_*}$ times a smooth function (or tensor) on the slab that does not depend on $t_*$. A \emph{generalized mode} is $e^{-i\sigma t_*}$ times a polynomial in $t_*$ with such coefficients.

\begin{proposition}\label{phys}
Let $c_0$ be the constant of Lemma \ref{bar}. For each $\delta\in(0,\frac14]$ and all $\eps\le\eps_0(\delta)$ the following holds. Let $(\dot g,\dot A)$ be a generalized mode with $P(\dot g,\dot A)=0$ and frequency
\[
 \sigma\ne0,\qquad -c_0\eps^2\le\im\sigma\le0,
\]
and let it be a finite sum of spherical harmonics. Then $(\dot g,\dot A)=D(X,\chi)$ with a generalized mode $(X,\chi)$ of the same frequency.
\end{proposition}

It is enough to prove this for modes. Indeed, let $e^{-i\sigma t_*}\sum_{n\le d}t_*^n u_n$ be a generalized mode. Its top part $e^{-i\sigma t_*}u_d$ is a mode in the kernel of $P$, hence equal to $D\xi$ with a mode $\xi$. Subtract $D(t_*^d\xi)$ and use induction on $d$.

It is also enough to consider one spherical harmonic of degree $l$ at a time. Harmonics split into \emph{axial} and \emph{polar} type (vector and scalar type in \cite{KI,H}). We use the reduction to radial equations of Kodama and Ishibashi \cite{KI} in the form given by Hintz \cite[Section 5]{H}. Equation numbers of \cite{H} refer to the arXiv version 2. We keep the letters $H,J,K,N,X,Y,Z$ of \cite{H} for the quantities that occur in the reduction. There the signature is $(+,-,-,-)$, which does not change the notion of a mode. We put
\[
 L=l(l+1),\qquad m=L-2 .
\]

\subsection{How the barrier lemma is used}\label{use}
Every radial equation below has the form
\begin{equation}\label{radial}
 -\frac{d^2u}{dr_*^2}+\mu\,\mathcal V(r)\,u=\sigma^2u ,
\end{equation}
where $e^{-i\sigma t}u(r)$ is a mode on the slab. By the form of $t_*$ this says that $u$ is outgoing in the sense of Section \ref{barrier}. Suppose that
\begin{equation}\label{B}
 \mathcal V=B\,(1+O(\eps))\quad\text{uniformly for }r=1+\eps y,\ y\in\mathcal D,
\end{equation}
with a constant $B\ge2$, where the error is uniform in $l$. By \eqref{W} and \eqref{x}, equation \eqref{radial} is \eqref{sch} with
\[
 A=B/\eps,\qquad U=\mathcal V/B,\qquad \lambda=\sigma/\eps^2 .
\]
So $u=0$ on the static interval if $-c_0\eps^2\le\im\sigma\le0$ and $\eps\le\eps_0(\delta)$.

Then the mode $e^{-i\sigma t}u$ also vanishes on the rest of the slab. Indeed, it is smooth across each horizon, so all its derivatives vanish there. Beyond the horizon it solves the same equation, which has a regular singular point at the horizon. A solution that vanishes to infinite order at a regular singular point is zero. We call this the \emph{horizon argument}.

\subsection{Axial modes, $l\ge2$}
The gauge invariant quantities are a one-form $J$ on the $(t,r)$ space and a function $K$. If both vanish, the perturbation is pure gauge with a mode as generator \cite[(5.71) and the text after it]{H}. By \cite[(5.73)--(5.74)]{H} there is a function $\Phi$ with $\star rJ=d(r\Phi)$. We take the primitive $r\Phi$ to be a mode, which is possible because $\sigma\ne0$. Then the constant of integration before \cite[(5.75)]{H} is a mode as well, so it is zero. The pair $\Psi=(\sqrt m\,\Phi,2rK)$ satisfies a system \eqref{radial} with the matrix potential
\begin{equation}\label{axial}
 \frac1{r^2}\Bigl(L-\frac{3M}r+\frac{4Q^2}{r^2}\Bigr)+\frac1{r^3}\begin{pmatrix}-3M&2Q\sqrt m\\2Q\sqrt m&3M\end{pmatrix} .
\end{equation}
The square of the last matrix is $(9M^2+4Q^2m)$ times the identity. So the system splits into two equations \eqref{radial} with
\begin{equation}\label{axialpot}
 \mathcal V_\pm=\frac1{r^2}\Bigl(L-\frac{3M}r+\frac{4Q^2}{r^2}\pm\frac{\sqrt{9M^2+4Q^2m}}r\Bigr) .
\end{equation}
At $r=1$ and with the limits \eqref{limits} this is $B_\pm=L\pm\sqrt{2L}$, because $9M^2+4Q^2m\to2L$. We have $B_\pm\ge6-\sqrt{12}>2$, and \eqref{B} holds. (These numbers were found in \cite{Co}.) Hence $\Psi=0$, so $J=0$ and $K=0$, and the mode is pure gauge.

\begin{remark}\label{correction}
The formula for the potentials $V_\pm$ on page 68 of \cite{H} omits the diagonal entries $\mp3M$ of the matrix in \eqref{axial} in the splitting. The correct splitting is \eqref{axialpot}; it agrees with \cite[(4.36)--(4.39)]{KI}. The mode stability theorem \cite[Theorem 5.1]{H}, which is used in the nonlinear stability theorem that we quote in Section \ref{exterior}, needs that $\mathcal V_\pm>0$ where $\mu>0$. This remains true for every non-degenerate Reissner--Nordstr\"om--de Sitter black hole and every $l\ge2$. We give the proof. Put $\mathsf x=M/r$ and $\mathsf q=Q^2/r^2$. From $\mu>0$ we get $\mathsf x<(1+\mathsf q)/2$. So $L-3\mathsf x+4\mathsf q>0$, and it is enough that
\[
 (L-3\mathsf x+4\mathsf q)^2-9\mathsf x^2-4\mathsf q(L-2)=L^2-6L\mathsf x+4L\mathsf q-24\mathsf x\mathsf q+16\mathsf q^2+8\mathsf q
\]
is positive. The right side decreases in $\mathsf x$. At $\mathsf x=(1+\mathsf q)/2$ it is equal to $L(L-3)+(L-4)\mathsf q+4\mathsf q^2$, which is positive since $L\ge6$. In \cite[Section 5.2]{H} the potentials $V_\pm$ are used only for this positivity, which excludes the modes with $\im\sigma\ge0$. So the rest of the argument there is unchanged.
\end{remark}

\subsection{Axial modes, $l=1$}
Now $\dot g=2rf\otimes_s\mathsf V$ and $\dot A=rK\mathsf V$, where $\mathsf V$ is dual to a rotation, $f$ is a one-form and $K$ a function on the $(t,r)$ space. By \cite[(5.88)]{H}, $r^4\star d(r^{-1}f)-4QrK$ is constant. It is also a mode with $\sigma\ne0$, so it is zero. Then $rK$ solves \eqref{radial} with $\mathcal V=2r^{-2}+4Q^2r^{-4}$ by \cite[(5.90)]{H}, and here $B=4$. So $K=0$, and $d(r^{-1}f)=0$. As $\sigma\neq0$, the closed mode $r^{-1}f$ has a primitive $\psi$ that is a mode, and the perturbation is $\Lie_X g$ with $X$ dual to $r^2\psi\mathsf V$.

\subsection{Polar modes, $l\ge2$}\label{polar}
The gauge invariant quantities are a symmetric two-tensor $\widetilde F$, a function $J$ and a one-form $\mathsf N$ on the $(t,r)$ space, defined in \cite[(5.25)--(5.26)]{H}. If they vanish, the perturbation is pure gauge with a mode as generator \cite[(5.27)]{H}. The equations give $\mathsf N=\star d\Pot$ with a function $\Pot$, which we take as a mode since $\sigma\ne0$. They also give $\tr\widetilde F=0$. In static coordinates one defines functions $\mathsf X,\mathsf Y,\mathsf Z$ by
\begin{equation}\label{XYZ}
 \widetilde F+2J\hat g=\mu\mathsf X\,dt^2-2\mu^{-1}\mathsf Z\,dt\,dr-\mu^{-1}\mathsf Y\,dr^2 ,
\end{equation}
where $\hat g=\mu\,dt^2-\mu^{-1}dr^2$, so $\mathsf X+\mathsf Y=4J$ \cite[(5.37)--(5.38)]{H}. Put
\begin{equation}\label{Phi}
 \Phi=\frac1H\Bigl(\frac{2\mathsf Z}{i\sigma}-4rJ\Bigr),\qquad H=m+\frac{6M}r-\frac{4Q^2}{r^2} .
\end{equation}
Since $\mathsf Z$ and $J$ are smooth across the horizons \cite[(5.61)]{H} and $H>0$ on the slab, $\Phi$ and $\Pot$ are modes. With $\tilde c=3M+\sqrt{9M^2+4Q^2m}$, the combinations
\begin{equation}\label{masters}
 \Psi_+=\Pot-\Bigl(\frac{Qm}{2\tilde c}+\frac Q{2r}\Bigr)\Phi,\qquad
 \Psi_-=\Bigl(\frac{\tilde c}{6M}-\frac{2Q^2}{3Mr}\Bigr)\Phi+\frac{4Q}{3M}\Pot
\end{equation}
solve \eqref{radial} with the potentials
\begin{equation}\label{polarpot}
 \mathcal V_\pm=\widetilde{\mathcal V}_\pm-\pa_r(\mu s_\pm)+\mu s_\pm^2,\qquad s_\pm=\pa_r\log H_\pm,
\end{equation}
\[
 H_+=1-\frac{4Q^2}{\tilde cr},\qquad H_-=m+\frac{\tilde c}r,\qquad \widetilde{\mathcal V}_+=\frac L{r^2H_+},\qquad \widetilde{\mathcal V}_-=\frac{Lm}{r^2H_-}
\]
\cite[(5.55)--(5.59)]{H}, \cite[(6.21)--(6.24)]{KI}. The functions $s_\pm$ and $\pa_rs_\pm$ are bounded uniformly in $l$ for $r=1+\eps y$, $y\in\mathcal D$, and there $\mu=O(\eps^3)$, $\pa_r\mu=O(\eps^2)$. So only $\widetilde{\mathcal V}_\pm$ matters in the limit. With $\tilde c\to2+\sqrt{2L}$ we find again
\begin{equation}\label{Bpolar}
 B_\pm=L\pm\sqrt{2L}\ ,
\end{equation}
and \eqref{B} holds uniformly in $l\ge2$. Hence $\Psi_\pm=0$ on the slab. The linear map $(\Phi,\Pot)\mapsto(\Psi_+,\Psi_-)$ in \eqref{masters} is invertible: its determinant is $-(\tilde c^2+4Q^2m)/(6M\tilde c)$. So $\Phi=\Pot=0$. Away from the horizons $\mathsf X,\mathsf Y,\mathsf Z$ are combinations of $\Phi,\Phi',\Pot,\Pot'$ \cite[(5.50)]{H}, so they vanish, and then $\widetilde F=0$, $J=0$, $\mathsf N=0$ on the whole slab by continuity. The mode is pure gauge.

\subsection{Polar modes, $l=1$}\label{dipole}
Here $m=0$, and the minus equation has $\widetilde{\mathcal V}_-=0$: there is no barrier. In fact this is the equation of a spherically symmetric scalar wave. It has a resonance close to $-i\kappa_e$, where $\kappa_e=\eps^2\delta(\frac13+O(\eps))$ is the surface gravity of the event horizon \cite[Proposition 8.6]{Co3}. For small $\delta$ it lies in the strip that we want to exclude. But this equation contains no physical field. That is known: Kodama and Ishibashi \cite[Appendix D]{KI} showed that $\Psi_+$ is the only dynamical gauge invariant quantity for $l=1$, and Dotti and Fern\'andez T\'io \cite[Section II.A.5]{DF} showed for the black holes \eqref{rnds} that it determines the perturbation up to gauge. We give the argument in the notation of \cite{H}, because we also need that the change of gauge is a mode on the whole slab.

For $l=1$ one component of the perturbation does not exist, and $\widetilde F,J,\mathsf N$ are no longer gauge invariant. By an algebraic choice of gauge we first arrange that $\mathbf X=0$ and $K=0$ in the notation of \cite[(5.79)]{H}. All steps stay in the class of modes. The remaining gauge freedom is one arbitrary function $\psi$ on the $(t,r)$ space, which is called $r^{-1}L$ in \cite[(5.81)]{H}. We write $\delta_\psi$ for the change of a quantity under it. Define $\Pot$ by $\mathsf N=\star d\Pot$ as before, and $\Phi$ by \eqref{Phi} with $m=0$. In static coordinates \cite[(5.81)]{H} gives, with $\mathsf k=\sqrt2$,
\[
 \delta_\psi  J=\frac1{\mathsf k}(\psi+r\mu\pa_r\psi),\qquad
 \delta_\psi \mathsf Z=-\frac\mu{\mathsf k}\pa_t\Bigl(2r^2\pa_r\psi+2r\psi-r^2\frac{\mu'}\mu\psi\Bigr),\qquad \delta_\psi \Pot=-\frac Q{\mathsf k}\psi .
\]
We have $\pa_t=-i\sigma$ and $4r\mu-2r^2\mu'-4r=-2rH$ by \eqref{mu}. So the derivatives of $\psi$ cancel in $\Phi$, and
\begin{equation}\label{variation}
 \delta_\psi \Phi=-\frac{2r}{\mathsf k}\psi,\qquad \delta_\psi \Pot=-\frac Q{\mathsf k}\psi .
\end{equation}
In particular $\Psi_+=\Pot-\frac Q{2r}\Phi$, which is \eqref{masters} for $m=0$, \emph{is gauge invariant}. It is a mode on the slab.

\begin{lemma}[{see \cite[Appendix D]{KI}, \cite[Section II.A.5]{DF}}]\label{residual}
Let $I$ be a component of $\{\mu\ne0\}$ in the slab. If $\Psi_+=0$ on $I$, then the change of gauge by the function $\psi=\mathsf k\Pot/Q$ makes the perturbation zero on $I$.
\end{lemma}
\begin{proof}
On the open interval $I$ we solve the linear ordinary differential equation for $\psi_1$ that makes $\tr\widetilde F=0$; it is the radial equation of a scalar wave with a source \cite[(5.82)]{H}, and it has no singular point in $I$. After this change of gauge all the equations of the case $l\ge2$ hold on $I$ with $m=0$. The remaining freedom is a $\psi$ with $\Box_g\psi=0$. We have $\tilde c=6M$. Since $\Pot=\frac Q{2r}\Phi$, \eqref{masters} gives $\Psi_-=\Phi$. Moreover $H_-=6M/r$, so $s_-=-1/r$ and $\mathcal V_-=\mu'/r$. Thus $\Phi$ solves \eqref{radial} with the potential $\mu\mu'/r$, and this is precisely the equation $\Box_g(\Phi/r)=0$ for a spherically symmetric function. So $\psi_2=\mathsf k\Phi/(2r)$ is an allowed change of gauge. By \eqref{variation} it makes $\Phi=0$ and $\Pot=0$. As in Section \ref{polar} then $\widetilde F=0$, $J=0$, $\mathsf N=0$, and in our gauge this means that the perturbation is zero. So the change of gauge by $\psi=\psi_1+\psi_2$ makes the perturbation zero. For the original $\Pot$ this means $\Pot-\frac Q{\mathsf k}\psi=0$ by \eqref{variation}, so $\psi=\mathsf k\Pot/Q$.
\end{proof}

The proof of the equation for $\Psi_+$ also uses $\tr\widetilde F=0$. But $\Psi_+$ is gauge invariant, so on each interval $I$ we may compute it after the change of gauge by $\psi_1$. Hence $\Psi_+$ solves \eqref{radial} with the potential $\mathcal V_+$ for $m=0$, and $B_+=4$ by the computation of \eqref{Bpolar}. So $\Psi_+=0$ on the static interval, and by the horizon argument on the whole slab. Lemma \ref{residual} applies on every component $I$. The function $\psi=\mathsf k\Pot/Q$ is a mode on the whole slab, smooth across the horizons. The change of gauge by this $\psi$ makes the perturbation zero on the dense set $\{\mu\ne0\}$, and by continuity everywhere. So the perturbation is pure gauge.

\subsection{Spherical modes, $l=0$}
This is the linear form of Birkhoff's theorem \cite[Section 5.5]{H}. The slab is the union of the parts $r<r_c$ and $r>r_e$. On each part there are coordinates $(t_0,r)$ that are regular across the horizon in it, and a change of gauge brings the perturbation to the form of a change of $M$ and $Q$. The generators are found by integration in $r$ from a fixed radius and by integration in $t_0$. Both keep the class of modes if $\sigma\ne0$. The changes of $M$ and $Q$ are constants, by the equations. They are also modes with $\sigma\ne0$, so they are zero. On the overlap $r_e<r<r_c$ the two generators differ by a mode $(X,\chi)$ with $D(X,\chi)=0$. Then $X$ is a constant multiple of $\pa_t$, and $d\chi=-\iota_XF$, so $\chi$ depends only on $r$. Both do not depend on $t$. A mode with $\sigma\ne0$ of this kind is zero, so the generators fit together. This completes the proof of Proposition \ref{phys}. \qed

\medskip
The map $D$ in \eqref{gauge} is injective on generalized modes with $\sigma\ne0$: if $D(X,\chi)=0$, then $X$ is a Killing field of \eqref{rnds}, hence a combination of $\pa_t$ and rotations, and $\iota_XF+d\chi=0$ determines $\chi$ up to a constant. All these have frequency $0$.

\section{Decay in the exterior}\label{exterior}

From now on $(g_{b_0},F_{b_0})$ is the black hole \eqref{rnds}, and $(g_b,F_b)$, with $b$ close to $b_0$, are the Kerr--Newman--de Sitter solutions with small angular momentum, on the slab of Section \ref{modes} \cite[Section 3]{H}. A constant duality rotation $F\mapsto\cos\vartheta_0F+\sin\vartheta_0\star F$ maps solutions to solutions and makes the magnetic charge zero. So we may take $F_b=dA_b$ purely electric.

\subsection{Gauge-fixed operators}
Let $P_b$ and $D_b$ be the operators of Section \ref{modes} for $(g_b,A_b)$. Let
\[
 C_b(\dot g,\dot A)=\bigl(\dv_{g_b}(\dot g-\tfrac12(\tr_{g_b}\dot g)g_b),\ \dv_{g_b}\dot A\bigr)
\]
be the linearized wave gauge and Lorenz gauge. After multiplication of the rows by constants, there is a first order operator $\mathcal B_b$, which consists of a symmetrized gradient and a gradient, such that
\[
 \Wop_b=P_b+\mathcal B_bC_b\qquad\text{and}\qquad \Gop_b=C_bD_b
\]
have principal part $\nabla^\alpha\nabla_\alpha$ on each component. From $P_bD_b=0$ we get $\Wop_bD_b=\mathcal B_b\Gop_b$. The operator $\Wop_b$ is the operator $L$ of \cite[Section 7]{H} without constraint damping, that is, with $\gamma_1=\gamma_2=\gamma_3=0$ there.

We write $\widehat{\Wop}_b(\sigma)$ for the stationary family $e^{i\sigma t_*}\Wop_be^{-i\sigma t_*}$, and similarly for the other operators. The poles of $\widehat{\Wop}_b(\sigma)^{-1}$ are the \emph{resonances}, and $\Res_I(\Wop_b)$ is the space of generalized modes in the kernel of $\Wop_b$ with frequencies in $I\subset\C$.

\subsection{The trapped set}
To find the decay rate that the theory of \cite{HV} allows, we must control two things on the trapped null geodesics: the expansion rate of the flow, and the growth of the polarization.

Let $r_P$ be the point where $\mathsf V=\mu/r^2$ has its maximum between $r_e$ and $r_c$. The trapped null geodesics of $g_{b_0}$ are the circular orbits at $r=r_P$. The orbits that are asymptotic to them satisfy $(dr_*/dt)^2=1-\mathsf V/\mathsf V(r_P)$. So per unit of $t$ the flow expands in the normal direction at the rate
\begin{equation}\label{expansion}
 \lambda_P=\eps^2\Bigl(-\frac{\mathsf V''}{2\mathsf V}\Bigr)^{1/2}\Big|_{x=0}\ \ge\ 2c_P\,\eps^2 ,
\end{equation}
where the derivatives are taken in $x$, and $c_P>0$ is universal by fact (a) of Section \ref{barrier}.

\begin{lemma}\label{skew}
For every $\varrho>0$ there are positive definite inner products on the bundles over the trapped set of $g_{b_0}$, smooth and homogeneous of degree $0$, for which the skew-adjoint part of the subprincipal operator of $\Wop_{b_0}$, divided by $|\sigma|$, is less than $\varrho$. The same is true for $\Gop_{b_0}$.
\end{lemma}
For $\Wop_{b_0}$ this is contained in \cite[Theorem 7.1, Lemma 7.2]{H}, where all $\gamma_j\ge0$ are allowed. We give a short direct proof, which also covers $\Gop_{b_0}$.
\begin{proof}
Let $\xi$ be the parallel covector along a trapped null geodesic. The subprincipal operator is, up to the factor $-i$, the transport operator $2\nabla_\xi+\mathsf M$, where $\nabla_\xi$ is the covariant derivative along the geodesic and $\mathsf M$ is the symbol at $\xi$ of the terms of first order \cite[Proposition 4.1]{HT}. We claim that the bundle has a filtration by subbundles that is invariant under the transport, such that the transport on each quotient of successive subbundles preserves a positive definite metric. This implies the lemma: choose complements, and multiply the metric on the $n$-th quotient by $\varrho_1^{-2n}$ with a small constant $\varrho_1$. The off-diagonal terms are bounded, since the trapped set is compact modulo time translation and scaling, and they become $O(\varrho_1)$.

For covectors that are only transported in parallel, the filtration is $\R\xi\subset\xi^\perp\subset T^*$, with the metrics given by the coefficient of $\xi$, by the metric $g$ on the plane $\mathsf E=\xi^\perp/\R\xi$, and by the pairing with $\xi$.

Let $e=\iota_\xi F$, so $e_\nu=\xi^\mu F_{\mu\nu}$ and $e\perp\xi$. For $\Wop$ the first order terms couple $\dot g$ and $\dot A$. The linearization of $\Ric(g)$ is $-\frac12\nabla^\alpha\nabla_\alpha\dot g$ up to gauge terms and terms of order zero. So the first row, normalized to principal part $\nabla^\alpha\nabla_\alpha$, contains $4\,\delta T$. In $\delta T$ we insert $\delta F_{\mu\nu}=\xi_\mu a_\nu-\xi_\nu a_\mu$. In the second row the first order terms come from $\delta\Gamma^\rho_{\lambda\nu}=\frac12(\xi_\lambda h^\rho{}_\nu+\xi_\nu h^\rho{}_\lambda-\xi^\rho h_{\lambda\nu})$ in $\nabla^\mu F_{\mu\nu}$. This gives $\mathsf M(h,a)=(\mathsf M_1a,\mathsf M_2h)$ with
\begin{align*}
 (\mathsf M_1a)_{\mu\nu}&=4\bigl(\xi_\nu F_\mu{}^\rho a_\rho+\xi_\mu F_\nu{}^\rho a_\rho+e_\mu a_\nu+e_\nu a_\mu-g_{\mu\nu}\,e\cdot a\bigr),\\
 (\mathsf M_2h)_\nu&=-c^\lambda F_{\lambda\nu}-e^\lambda h_{\lambda\nu},\qquad c_\nu=\xi^\mu h_{\mu\nu}-\tfrac12\xi_\nu\tr h .
\end{align*}
The symbol of the gauge operator is $(h,a)\mapsto(c,d)$ with $d=\xi\cdot a$. It is onto. Let $\mathsf K$ be its kernel. The symbol of $D$ has as image the space $\mathsf G\subset\mathsf K$ of all $(\xi\otimes X+X\otimes\xi,\ \chi\xi)$. We compute $\mathsf M$ on the three quotients of $0\subset\mathsf G\subset\mathsf K\subset S^2T^*\oplus T^*$.
\begin{itemize}
\item On $\mathsf G$, in terms of $(X,\chi)$, it is $(X,\chi)\mapsto(0,-e\cdot X)$.
\item On the last quotient, in terms of $(c,d)$, it is $(c,d)\mapsto(4d\,e,0)$.
\item The quotient $\mathsf K/\mathsf G$ consists of the pairs $(h,a)$ of a trace-free symmetric tensor and a covector on the plane $\mathsf E$. We see this by restriction to $\xi^\perp$, where $c=0$ and $d=0$ give that $h$ and $a$ vanish on $\xi$ and that the trace of $h$ on $\mathsf E$ is zero. There $\mathsf M$ is
\[
 (h,a)\mapsto\bigl(4(e\otimes a+a\otimes e-(e\cdot a)g),\ -h(e,\cdot)\bigr) .
\]
It is skew for the metric $|h|^2+8|a|^2$, since $\langle4(e\otimes a+a\otimes e),h\rangle=8h(e,a)$ and $\tr h=0$.
\end{itemize}
So on $\mathsf K/\mathsf G$ the full transport preserves a metric. On the other two pieces $\mathsf M$ maps the covector part to the scalar part, or the scalar part to the covector part, and is zero otherwise. So we get invariant filtrations if we add the scalar part at the beginning, or at the end, of the filtration $\R\xi\subset\xi^\perp\subset T^*$. This proves the claim for $\Wop$. For $\Gop$ we have
\[
 \Gop(X,\chi)=\bigl(\nabla^\alpha\nabla_\alpha X_\nu+\Ric_\nu{}^\mu X_\mu,\ \nabla^\alpha\nabla_\alpha\chi+\nabla^\nu(X^\mu F_{\mu\nu})\bigr),
\]
so $\mathsf M(X,\chi)=(0,-e\cdot X)$, and we argue as for $\mathsf G$.
\end{proof}

\begin{lemma}\label{strip}
There is a universal constant $c_1>0$ such that for each $\delta$, each small $\eps$, and all $b$ sufficiently close to $b_0$ the following holds. The operators $\Wop_b$ and $\Gop_b$ have finitely many resonances in the strip $-c_1\eps^2\le\im\sigma\le0$. There is a number $\mathsf C$, locally uniform in $b$, such that for $|\re\sigma|\ge\mathsf C$ in this strip the inverses exist and are bounded by powers of $|\sigma|$, from smooth sources to each Sobolev space, with a finite loss of derivatives. If $I$ is a bounded open set in the strip without resonances of $\Wop_{b_0}$ on its boundary, then $\Res_I(\Wop_b)$ has constant dimension and a basis that depends continuously on $b$, for $b$ near $b_0$. The same holds for $\Gop_b$.
\end{lemma}
\begin{proof}
We apply \cite[Theorem 5.4 and Proposition 5.11]{HV}, which hold for Kerr--Newman--de Sitter metrics by \cite[Section 4]{H}. They need a stationary operator with scalar principal part, and the bound \cite[(5.5)]{HV} for the skew-adjoint part at the trapped set, with a constant below half of the minimal expansion rate \cite[Remark 5.1]{HV}. Our operators are stationary with smooth coefficients. Then this constant enters only through the estimate at the trapped set. That estimate is due to Dyatlov \cite[Theorem 1]{Dy}, and it holds for a skew-adjoint part below half of the minimal expansion rate by \cite[Section 4.4 and Theorem 4.7]{HVq}. Smaller constants are used in \cite{HV} to simplify the treatment of perturbations with nonsmooth coefficients, which do not occur here. All constants are locally uniform in $b$ \cite[Section 4.4]{HVq}, \cite[Section 5.1.2]{HV}. The threshold at the horizons only fixes how large the Sobolev order must be.

These theorems give some strip below the real axis but not its width. We get the width by applying them to $e^{\rho t_*}\Wop_be^{-\rho t_*}$ with $\rho=c_1\eps^2$ and $c_1=\frac12c_P$. Its stationary family at $\sigma$ is $\widehat{\Wop}_b(\sigma-i\rho)$. So the strip for the new operator is the strip that we want for $\Wop_b$, if the hypothesis at the trapped set still holds. It asks for a positive definite inner product for which
\[
 |\sigma|^{-1}\,\bigl|\text{skew-adjoint part of the subprincipal operator}\bigr|<\tfrac12\nu_{\min}\qquad\text{on the trapped set},
\]
where $\nu_{\min}$ is the minimal expansion rate of the Hamilton flow of $\xi\mapsto g_b^{-1}(\xi,\xi)$ on $|\sigma|=1$.

We check it at $b_0$. On the trapped set $r$ is constant, and on $|\sigma|=1$ this flow moves $t_*$ at the speed $2|g_{b_0}^{-1}(dt_*,\xi)|=2/\mu(r_P)$. So $\nu_{\min}=2\lambda_P/\mu(r_P)$. The conjugation replaces the covector $\xi$ by $\xi+i\rho\,dt_*$. This adds $2i\rho\,g_{b_0}^{-1}(dt_*,\xi)$ to the terms of first order, so on $|\sigma|=1$ it changes the skew-adjoint part by $2\rho/\mu(r_P)$ in absolute value. Before the conjugation this part is less than any given $\varrho>0$, by Lemma \ref{skew}. By \eqref{expansion} we have $\rho=\frac12c_P\eps^2\le\frac14\lambda_P$. So for small $\varrho$
\[
 \varrho+\frac{2\rho}{\mu(r_P)}\ \le\ \varrho+\frac{\lambda_P}{2\mu(r_P)}\ <\ \frac{\lambda_P}{\mu(r_P)}=\tfrac12\nu_{\min}.
\]
The strict inequality persists for $b$ near $b_0$, with the same inner product. The same proof works for $\Gop_b$. For the last statement see \cite[Proposition 5.11]{HV}.
\end{proof}

\subsection{Gauge resonances}
The operators $\Wop_b$ have resonances that come only from the gauge, and they may lie close to the real axis. The next lemma says that in the strip there are no others.

\begin{lemma}\label{ker}
Let $I$ be a bounded open set in $\{-\min(c_0,c_1)\eps^2<\im\sigma<0\}$ whose boundary contains no resonance of $\Wop_{b_0}$ or $\Gop_{b_0}$. For all $b$ sufficiently close to $b_0$
\[
 \{u\in\Res_I(\Wop_b):\ C_bu=0\}=D_b\Res_I(\Gop_b) .
\]
\end{lemma}
\begin{proof}
The inclusion ``$\supset$'' follows from $\Wop_bD_b=\mathcal B_b\Gop_b$ and $C_bD_b=\Gop_b$. For $b=b_0$ let $u$ be in the left side. Then $P_{b_0}u=0$. The finite dimensional space $\Res_I(\Wop_{b_0})$ is invariant under rotations, so $u$ is a finite sum of spherical harmonics. Proposition \ref{phys} gives $u=D_{b_0}\xi$ with a generalized mode $\xi$, and $\Gop_{b_0}\xi=C_{b_0}u=0$. So equality holds at $b_0$, and $D_{b_0}$ is injective on $\Res_I(\Gop_{b_0})$.

Now let $b$ move. By Lemma \ref{strip} the two spaces $\Res_I$ have constant dimension and continuous bases. The rank of $C_b$ on the first space and the rank of $D_b$ on the second cannot drop for $b$ close to $b_0$. So the dimension of the left side cannot increase, the dimension of the right side cannot decrease, and the inclusion is an equality.
\end{proof}

\subsection{The nonlinear solution}

\begin{proposition}\label{fast}
Put $c=\frac12\min(c_0,c_1)$. Let $\delta\in(0,\frac14]$ and $\eps\le\eps_0(\delta)$. Consider smooth data on the initial surface $t_*=0$ of the slab that are close enough in $H^{21}$ to the data of $(g_{b_0},F_{b_0})$. Their development contains the slab for all $t_*\ge0$. After a duality rotation there are $b$ close to $b_0$, late coordinates and a potential $A$ of $F$ on a slightly smaller slab, still reaching beyond both horizons, in which
\begin{equation}\label{fastrate}
 (g,A)=(g_b,A_b)+O\bigl(e^{-c\eps^2t_*}\bigr)
\end{equation}
together with all derivatives. As the data tend to those of $b_0$, also $b\to b_0$.
\end{proposition}
\begin{proof}
By the nonlinear stability theorem \cite[Theorem 9.2, Remark 9.3]{H} there is a solution on the whole slab, and \eqref{fastrate} holds in the gauge of that theorem with some rate $\alpha_{\mathrm{in}}>0$ in place of $c\eps^2$. The rate $\alpha_{\mathrm{in}}$ depends only on $b_0$ \cite[Theorem 1.1]{H}, because it is a weight that is fixed by the linear theory at $b_0$ before the data are chosen. So it is the same for all data near those of $b_0$. We know nothing about its size. We may assume $\alpha_{\mathrm{in}}<c\eps^2$. The solution comes from a Nash--Moser iteration that starts at $b_0$, and $b$ depends continuously on the data, see the proof of \cite[Theorem 9.2]{H} and \cite[Theorem 11.2]{HV}. So $b\to b_0$ as the data tend to those of $b_0$.

Suppose that $u=(g,A)-(g_b,A_b)$ is $O(e^{-\alpha t_*})$ with all derivatives, where $\alpha<c\eps^2$. We show that after a change of gauge the rate is at least $1.3\alpha$. Choose lines $\im\sigma=-a$ and $\im\sigma=-a'$ without resonances of $\Wop_{b_0}$ and $\Gop_{b_0}$, with
\[
 0.8\alpha<a<0.9\alpha,\qquad 1.3\alpha<a'<1.5\alpha .
\]
Multiply $u$ by a smooth function of $t_*$ that is $0$ at early times and $1$ at late times, and call the result $v$. Since $(g,A)$ and $(g_b,A_b)$ both solve the equations, Taylor's formula gives $P_bv=O(e^{-2\alpha t_*})$ with all derivatives, for large $t_*$. Let $\hat v(\sigma)=\int e^{i\sigma t_*}v\,dt_*$. It is holomorphic for $\im\sigma>-\alpha$. On the first line
\begin{equation}\label{split}
 \hat v=\widehat D_b\widehat\Gop_b^{-1}\widehat C_b\hat v+\widehat\Wop_b^{-1}\widehat{P_bv} .
\end{equation}
Indeed the difference $\hat z$ of $\hat v$ and the first term on the right satisfies $\widehat C_b\hat z=0$, so $\widehat\Wop_b\hat z=\widehat P_b\hat z=\widehat{P_bv}$. The first term in \eqref{split} is the transform of $D_b\xi_0$ with $\xi_0=O(e^{-at_*})$, by Lemma \ref{strip}. In the second term the source is holomorphic for $\im\sigma>-2\alpha$, and we may shift the contour to the second line. The remainder is $O(e^{-a't_*})$. The residues between the lines add up to a generalized mode sum $\mathsf R$ with $\Wop_b\mathsf R=0$. Also $C_b\mathsf R=0$, since $\widehat C_b\widehat\Wop_b^{-1}\widehat{P_bv}=\widehat C_b\hat z=0$ on the first line and hence identically. All its frequencies lie in $-1.5c\eps^2<\im\sigma<0$ and in a bounded set. Lemma \ref{ker} gives $\mathsf R=D_b\xi_1$ with $\xi_1=O(e^{-at_*})$. Taking real parts, we obtain a vector field $X$ and a function $\chi$ with
\[
 u=D_b(X,\chi)+O(e^{-a't_*}),\qquad (X,\chi)=O(e^{-at_*}) .
\]
Now pull $(g,A)$ back by the flow of $-X$ at time one, and add $d(\iota_XA_b-\chi)$ to the potential. Since $\Lie_XA_b=\iota_XF_b+d(\iota_XA_b)$, this removes $D_b(X,\chi)$. The new errors are quadratic, of size $O(e^{-2at_*}+e^{-(a+\alpha)t_*})$, and $2a>1.6\alpha$. So the new rate is $a'>1.3\alpha$.

After finitely many steps the rate is at least $c\eps^2$. The number of steps is at most $1+\log(c\eps^2/\alpha_{\mathrm{in}})/\log1.3$. This number, the lines and a decreasing sequence of slabs can be fixed in advance for $b_0$. Then we shrink the neighborhood of the data, so that $b$ is close enough to $b_0$ for all uses of Lemmas \ref{strip} and \ref{ker}. At late times the flows map each slab into the previous one.
\end{proof}

\section{The interior down to a null boundary}\label{interior}

Let $\kappa=\kappa_i(b)$ be the surface gravity of the inner horizon of the final black hole $(g_b,F_b)$, for the time normalization of the exterior. We write $\hat g=g_b$ and $\hat F=F_b$ in this section and the next.

\subsection{Universal coordinates}\label{coords}
For the static black hole \eqref{rnds} put $\mathsf u=t-r_*$ in the interior $r_i<r<r_e$, where the future is the direction of decreasing $r$. In the coordinates
\begin{equation}\label{wq}
 w=\kappa\mathsf u,\qquad q=(r-r_i)/\kappa,\qquad s=-w-q
\end{equation}
the solution is
\[
 g=-\frac{\mu}{\kappa^2}dw^2-2\,dw\,dq+(r_i+\kappa q)^2g_{\Sph},\qquad F=\frac{Q}{r^2}\,dq\wedge dw .
\]
Since $\mu'(r_i)=-2\kappa$, and since by \eqref{W} the higher derivatives of $\mu/\kappa^2$ in $q$ are $O(\eps)$, we have $-\mu/\kappa^2=2q+O(\eps)$. So as $\eps\to0$ the solution converges for $|q|\le1$, with all derivatives and uniformly in $\delta$, to
\begin{equation}\label{model}
 g_\infty=2q\,dw^2-2\,dw\,dq+g_{\Sph},\qquad F_\infty=\tfrac1{\sqrt2}\,dq\wedge dw .
\end{equation}
This is the product of a flat Lorentzian plane and a round sphere. It contains no parameter, so \emph{estimates near it have universal constants}.

The rotating solutions have the same form. For angular momentum $\mathsf a$ write $\varrho^2=r^2+\mathsf a^2\cos^2\theta$ and let $\Delta_r,\Delta_\theta$ be the usual functions, and $\lambda_{\mathsf a}=\Lambda\mathsf a^2/3$. In coordinates $(\mathsf u,r,\theta,\phi_*)$ with $d\mathsf u=dt-(1+\lambda_{\mathsf a})(r^2+\mathsf a^2)dr/\Delta_r$ and $d\phi_*=d\phi-(1+\lambda_{\mathsf a})\mathsf a\,dr/\Delta_r$ the metric is
\begin{equation}\label{knds}
\begin{split}
 g_b={}&-\frac{\Delta_r}{(1+\lambda_{\mathsf a})^2\varrho^2}\,\alpha_*^2-\frac{2}{1+\lambda_{\mathsf a}}\,\alpha_*\,dr+\frac{\varrho^2}{\Delta_\theta}d\theta^2\\
 &+\frac{\Delta_\theta\sin^2\theta}{(1+\lambda_{\mathsf a})^2\varrho^2}\bigl(\mathsf a\,d\mathsf u-(r^2+\mathsf a^2)d\phi_*\bigr)^2,\qquad \alpha_*=d\mathsf u-\mathsf a\sin^2\theta\,d\phi_* .
\end{split}
\end{equation}
It is smooth across the inner horizon, where $\Delta_r=0$. We replace $\phi_*$ by the corotating angle $\phi_*-\mathsf a(r_i^2+\mathsf a^2)^{-1}\mathsf u$ and define $w,q,s$ by \eqref{wq} with $r_i$ and $\kappa$ of the black hole $b$. The set $q=0$ is the inner horizon, which is null. For fixed $\delta,\eps$ the fields depend smoothly on $b$. So for $\eps$ small, and then $b$ close to $b_0$, the solution $(\hat g,\hat F)$ is as close as we like to \eqref{model} on $|q|\le1$, in any fixed $C^n$ norm, uniformly in $s$. We always assume this. We write $\vartheta$ for points of the sphere, and we use $(s,q,\vartheta)$ as coordinates.

For \eqref{model} we have $g_\infty^{-1}(ds,ds)=-2-2q$, and the radial null directions are
\begin{equation}\label{speeds}
 \frac{dq}{ds}=-1\qquad\text{and}\qquad\frac{dq}{ds}=-\frac q{1+q} .
\end{equation}
So for $|q|\le\frac3{10}$ the function $s$ is a time function, increasing to the future, and $T=\pa_s-\frac12\pa_q$ is future timelike. We fix $q_0=\frac1{10}$. The surface $q=q_0$ is spacelike, and future directed causal curves cross it in the direction of decreasing $q$.

\subsection{Gauge-fixed equations}
We write $g=\hat g+\dot g$ and $F=\hat F+d\dot A$, and collect the unknowns in $\Upsilon=(\dot g,\dot A)$. Put
\begin{equation}\label{wavegauge}
 \mathsf W^\lambda=g^{\mu\nu}\bigl(\Gamma(g)-\Gamma(\hat g)\bigr)^\lambda_{\mu\nu},\qquad \mathsf w=g^{\mu\nu}\widehat\nabla_\mu\dot A_\nu .
\end{equation}
The gauge conditions are $\mathsf W=0$ and $\mathsf w=0$. Instead of \eqref{em} we solve
\begin{equation}\label{gaugefixed}
 \Ric(g)-\Lambda g-2T=\tfrac12\Lie_{\mathsf W}g,\qquad \nabla^\mu F_{\mu\nu}=-\pa_\nu\mathsf w .
\end{equation}
The terms on the right cancel the second derivatives of $\dot g$ and $\dot A$ that are not of the form $g^{\mu\nu}\widehat\nabla_\mu\widehat\nabla_\nu$. Since $(\hat g,\hat F)$ solves \eqref{em}, the system has the form
\begin{equation}\label{reduced}
 g^{\mu\nu}\widehat\nabla_\mu\widehat\nabla_\nu\Upsilon=\mathcal Q(\cdot,\Upsilon,\widehat\nabla\Upsilon),\qquad \mathcal Q(\cdot,0,0)=0 ,
\end{equation}
where $\mathcal Q$ is smooth. The Bianchi identity, $\nabla^\mu T_{\mu\nu}=F_\nu{}^\alpha\nabla^\mu F_{\mu\alpha}$ and $\nabla^\nu\nabla^\mu F_{\mu\nu}=0$ show that every solution satisfies
\begin{equation}\label{gaugewave}
 \nabla^\mu\nabla_\mu\mathsf w=0,\qquad \nabla^\mu\nabla_\mu\mathsf W_\nu+\Ric_\nu{}^\mu\mathsf W_\mu=4F_\nu{}^\alpha\pa_\alpha\mathsf w .
\end{equation}

The data are chosen as usual \cite[Section 2.2]{H}, \cite{CB}. Given geometric data on a spacelike surface, one takes for $g$ the lapse and shift of $\hat g$ there, takes for $\dot A$ the tangential part of a given potential and normal part zero, and uses $\mathsf W=0$, $\mathsf w=0$ to fix the remaining normal derivatives. Then the data for $\Upsilon$ are smooth functions of the geometric data and vanish for the data of $(\hat g,\hat F)$. By the constraints, the normal derivatives of $\mathsf W$ and $\mathsf w$ vanish as well. So $\mathsf W$ and $\mathsf w$ vanish in the domain of dependence by \eqref{gaugewave}, and there \eqref{em} holds.

\subsection{From the event horizon to $q=q_0$}\label{passage}
Fix a radius $r_A<r_e$ inside the slab of Proposition \ref{fast} and larger than $r_i+2\kappa q_0$. The late part of the surface $\Sigma_A=\{r=r_A\}$ is spacelike. On it $\mathsf u-t_*$ is constant, up to a rotation of the sphere. So the data on $\Sigma_A$ differ from those of $(\hat g,\hat F)$ by $O(e^{-c\eps^2\mathsf u})$, with all derivatives.

The region between $r=r_A$ and $q=\frac12q_0$ lies strictly between the inner and the event horizon of $\hat g$, and $-r$ is a time function there. The background does not depend on $\mathsf u$. So the usual energy estimate for \eqref{reduced} on a finite time interval holds with the same constant on all translates of a unit $\mathsf u$-interval, enlarged by the maximal speed of propagation times the length of the radial interval. Therefore the solution exists on $\{\mathsf u>\mathsf u_0+\mathsf C(r_A-r)\}$ down to $q=\frac12q_0$, if $\mathsf C$ is larger than the maximal speed and $\mathsf u_0$ is large, and it is $O(e^{-c\eps^2\mathsf u})$ with all derivatives. The constants here may depend on $\delta$ and $\eps$. By \eqref{wq}, near $q=q_0$ this says
\begin{equation}\label{N}
 \Upsilon=O(e^{Ns})\quad(s\to-\infty)\ \text{ with all derivatives},\qquad N=\frac{c\,\eps^2}{\kappa} .
\end{equation}
By \eqref{kappa} the exponent $N$ is about $3c/\delta$. This is the only place where the smallness of $\delta$ is used.

\subsection{Solving from the infinite past}

\begin{lemma}\label{past}
For each integer $j\ge4$ there is a universal number $N_j$ such that the following holds if $N>N_j$. There are $s_0\in\R$ and a solution $\Upsilon$ of \eqref{reduced} of class $C^j$ on $\{s<s_0,\ -2q_0<q<\frac{11}{10}q_0\}$ that agrees with the solution of Section \ref{passage} near $q=q_0$. All its derivatives up to order $j$ are $O(e^{Ns})$.
\end{lemma}
\begin{proof}
\emph{Setup.} In \eqref{reduced} we replace the variable $q$ in the coefficients by a smooth bounded function of $q$ that is equal to $q$ for $|q|\le2q_0$ and has values in $[-3q_0,3q_0]$. The new system is defined for all $q\in\R$. It is still hyperbolic with time function $s$, it still has the solution $\Upsilon=0$, and its coefficients have universal bounds. Let $\Upsilon_+$ be the solution of Section \ref{passage}, multiplied by a smooth function of $q$ that is $1$ for $q\le\frac{12}{10}q_0$ and $0$ for $q\ge\frac{15}{10}q_0$. We consider it on $q\ge q_0$. Let $\mathcal J$ be the error that $\Upsilon_+$ makes in the new system. It is supported in $\frac{12}{10}q_0\le q\le\frac{15}{10}q_0$, and it is $O(e^{Ns})$ with all derivatives. We extend it by zero and solve the new system with $\mathcal J$ added on the right side.

\emph{Existence.} For $T_0>0$ let $\Upsilon^{T_0}$ be the solution on $\R\times\Sph$ with zero data at $s=-T_0$. Let $E(s)$ be the square root of its energy of order $n=j+3$; it is equivalent to $\|\Upsilon\|_{H^{n+1}}+\|\pa_s\Upsilon\|_{H^n}$ on the slice. The standard energy estimate for quasilinear wave equations \cite{HKM} gives
\begin{equation}\label{energy}
 E'(s)\le C_n\bigl(E(s)+\|\mathcal J(s)\|_{H^n}\bigr)\qquad\text{as long as }E\le\varrho_n ,
\end{equation}
where $C_n,\varrho_n>0$ are \emph{universal}. To see this, note that
\[
 g_\infty(T,T)=\tfrac12(q-1),\qquad g_\infty^{-1}(ds,ds)=-2-2q\qquad\bigl(T=\pa_s-\tfrac12\pa_q\bigr),
\]
and that both are at most $-\frac7{20}$ for $|q|\le3q_0$. We require that $(\hat g,\hat F)$ differs from \eqref{model} in $C^{n+2}$ by less than a small number that depends only on $n$, and we choose $\varrho_n$ small. Then with the multiplier $T$ the energy density on the slices controls $|\pa\Upsilon|^2$ with a universal constant, for the metric $g$ in place of $g_\infty$ too. Now differentiate \eqref{reduced} up to $n$ times in $q$ and $\vartheta$. The commutators consist of terms $\pa^ag^{\mu\nu}\,\pa^b\pa_\mu\pa_\nu\Upsilon$ with $1\le|a|\le n$ and $|a|+|b|\le n$. The derivatives of $\mathcal Q$ consist of products that contain at least one factor $\pa^b\Upsilon$ or $\pa^b\pa\Upsilon$ with $|b|\le n$. By the Sobolev inequality and the equation, which gives $\pa_s^2\Upsilon$, all these terms are at most $C_nE$ in $L^2$. Here $C_n$ depends only on $n$ and on the $C^{n+2}$ norm of the background, which is close to that of \eqref{model}. If $N>C_n+1$, integration from $-T_0$ gives $E(s)\le Ce^{Ns}$ with $C$ independent of $T_0$. For $s_0$ negative enough this is below $\varrho_n/2$ on $(-T_0,s_0]$, so $\Upsilon^{T_0}$ exists up to $s_0$.

\emph{Limit.} The difference of $\Upsilon^{T_0}$ and $\Upsilon^{T_1}$ with $T_1>T_0$ satisfies a linear wave equation without source. Its first order energy is $O(e^{-NT_0})$ at $s=-T_0$ and grows at most like $e^{C_n'(s+T_0)}$ with a universal $C_n'$. If $N>C_n'$, then $\Upsilon^{T_0}$ converges as $T_0\to\infty$ on each slice, first in the energy norm and then, by interpolation with the uniform bound, in $H^{n}$. The limit $\Upsilon$ is $O(e^{Ns})$. The equation gives the time derivatives. By Sobolev embedding $\Upsilon$ is of class $C^j$. So $N_j=\max(C_n+1,C_n')$ is sufficient here.

\emph{Agreement.} On $q\ge q_0$ both $\Upsilon^{T_0}$ and $\Upsilon_+$ solve the new system with the source $\mathcal J$. Their difference is $O(e^{-NT_0})$ at $s=-T_0$. Future causal curves leave the region $q\ge q_0$ through $q=q_0$, so the energy flux through this surface has the good sign. The same argument as above gives $\Upsilon=\Upsilon_+$ for $q\ge q_0$. By local uniqueness for the Cauchy problem from $q=q_0$ the solutions also agree a little below $q_0$. For $-2q_0<q<\frac{12}{10}q_0$ the new system is \eqref{reduced}, and $\mathcal J=0$.
\end{proof}

\subsection{The boundary of the true development}
The function $\Upsilon$ solves the gauge-fixed system on both sides of $q=0$, but it is determined by the data only as far as causal curves from $q=q_0$ reach. We now find this region.

\begin{lemma}\label{graph}
After increasing the universal number $N_j$ and decreasing $s_0$, there is a function $\beta(s,\vartheta)$ of class $C^{j-2}$ on $s<s_0$, with $|\beta|<q_0$ and $\beta=O(e^{Ns})$ together with its derivatives up to order $j-2$, such that the following holds.
\begin{enumerate}
\item The hypersurface $q=\beta$ is null for $g$.
\item Let $f=q-\beta(s,\vartheta)$. Along every future directed causal curve in $\{0\le f,\ q\le q_0\}$, parametrized by $s$, we have $df/ds\le-\frac12f$.
\item Every point with $0<f$ and $q\leq q_0$ lies on a past directed null curve in $\{f>0\}$ that reaches $q=q_0$ and on which $df/ds\ge-C_\beta f$, with a constant $C_\beta$.
\item In the region
\[
 \U=\{(s,q,\vartheta):\ s<s_0,\ \beta(s,\vartheta)<q<q_0\}
\]
the fields $g=\hat g+\dot g$ and $F=\hat F+d\dot A$ are smooth and solve \eqref{em}.
\end{enumerate}
\end{lemma}
\begin{proof}
For a point $(s,q,\vartheta)$ and a covector $\xi$ on the sphere let
\begin{equation}\label{Ham}
 \Ham(s,\vartheta,q,\xi)=\max\{\dot q-\xi(\dot\vartheta):\ \pa_s+\dot q\,\pa_q+\dot\vartheta\ \text{is future directed causal}\} .
\end{equation}
The admissible $(\dot q,\dot\vartheta)$ form a solid ellipsoid with uniform bounds. So the maximum is attained at one null vector, and $\Ham$ is as smooth as $g$, with universal bounds near $\xi=0$. For \eqref{model} and $\xi=0$ the maximum is $-q/(1+q)$ by \eqref{speeds}. Hence for $|q|\le q_0$, small $\xi$ and $s_0$ negative enough,
\begin{equation}\label{decrease}
 \pa_q\Ham\le-\tfrac12 .
\end{equation}
The hypersurface $q=\beta$ is null, with the region $q>\beta$ on the side described in (2), if
\begin{equation}\label{eikonal}
 \pa_s\beta=\Ham(s,\vartheta,\beta,d_\vartheta\beta) .
\end{equation}
For the stationary metric $\hat g$ the solution is $\beta=0$. So $\Ham(s,\vartheta,0,0)$ and its $\vartheta$-derivatives of order at most $j$ are $O(e^{Ns})$.

We solve \eqref{eikonal} with $\beta=0$ at $s=-T_0$ by the method of characteristics. Apply $n\le j-1$ derivatives in $\vartheta$. The term with $n+1$ derivatives of $\beta$ is a transport term along the vector field $\pa_\xi\Ham$ on the sphere. The other terms are bounded by $C\|\beta(s)\|_{C^{j-1}}+C'e^{Ns}$ with a universal $C$, as long as $\|\beta(s)\|_{C^{j-1}}$ is small. If $N>C+1$, integration along the characteristics gives $\|\beta(s)\|_{C^{j-1}}\le C''e^{Ns}$ with $C''$ independent of $T_0$. So the solution exists up to a fixed $s_0$. Let $T_0\to\infty$. A subsequence converges in $C^{j-2}$ on compact sets, and \eqref{eikonal} gives the derivatives in $s$. This proves (1).

For (2), let a future causal curve have velocity $(\dot q,\dot\vartheta)$ at a point with $f\ge0$. Then
\[
 \dot f=\dot q-d_\vartheta\beta(\dot\vartheta)-\pa_s\beta\ \le\ \Ham(s,\vartheta,q,d_\vartheta\beta)-\Ham(s,\vartheta,\beta,d_\vartheta\beta)\ \le\ -\tfrac12f
\]
by \eqref{Ham}, \eqref{eikonal} and \eqref{decrease}. For (3) follow backwards the null vector that attains the maximum in \eqref{Ham} with $\xi=d_\vartheta\beta(s,\vartheta)$. Then the first inequality is an equality, and $\dot f\ge-C_\beta f$ since $\Ham$ is Lipschitz in $q$. By (2) $f$ grows at least exponentially towards the past, so the curve reaches $q=q_0$.

For (4) let $z\in\U$. By (2) every past directed causal curve from $z$ stays in $\{f\ge f(z)\}$ until it reaches $q=q_0$, and this happens after a bounded change of $s$. So $z$ lies in the domain of dependence of the surface $q=q_0$, where the data are smooth and satisfy the gauge conditions. Hence \eqref{em} holds, and the solution is smooth by persistence of regularity.
\end{proof}

\section{Solving the equations across the boundary}\label{across}

Beyond the null hypersurface $q=\beta$ the fields of Lemma \ref{past} are regular but need not solve \eqref{em}, because no constraint equation is available there. We now change them beyond the hypersurface, so that they solve \eqref{em}. The construction changes only normal derivatives on a spacelike surface.

\begin{proposition}\label{cross}
Let $j=k+11$ in Lemmas \ref{past} and \ref{graph}. There are a point $y_1$ with $q=\beta$, $s<s_0$, an open ball $\mathbb B$ around $y_1$ in the coordinates $(s,q,\vartheta)$, and a solution $(g',F')$ of \eqref{em} of class $C^k$ on $\mathbb B$, that agrees with $(g,F)$ on $\mathbb B\cap\{q>\beta\}$.
\end{proposition}
\begin{proof}
\emph{Step 1: the surface.} Fix a point $y_0$ on $q=\beta$. Let $S$ be a small smooth surface through $y_0$ that is spacelike for $g$, and let $K$ be its second fundamental form. The surface $S$ meets the null hypersurface transversally in a two-dimensional surface $S_0$ of class $C^{j-2}$. Let $x$ be the signed distance in $S$ from $S_0$, positive for $q>\beta$, and let $y^A$ be coordinates on $S_0$, extended along the geodesics normal to $S_0$. In these coordinates
\[
 h=dx^2+\gamma_{AB}\,dy^Ady^B,\qquad K_{xx}=u,\quad K_{xA}=v_A,\quad K_{AB}=\mathsf S_{AB}+\tfrac12p\,\gamma_{AB},\quad \tr_\gamma\mathsf S=0 .
\]
If we keep the tangent space of $S$ at $y_0$ and change the second derivatives of $S$, we can give $K$ any value at $y_0$. We choose $p=1$, $u=-1$ at $y_0$. After shrinking $S$ we have
\begin{equation}\label{sign}
 a_0:=-u/p>0\qquad\text{on }S .
\end{equation}

\emph{Step 2: the constraints as an evolution in $x$.} This idea is due to R\'acz \cite{Ra}. We keep $h$, $\mathsf S_{AB}$, the magnetic field $B$ and the components $E^A$ of the electric field on all of $S$. The field $B$ satisfies $\dv_hB=0$ on all of $S$, because $F=\hat F+d\dot A$ is closed. For $x<0$ we change $E^x$, $u$, $v_A$, $p$. First let $E'^x$ solve
\begin{equation}\label{gauss}
 \pa_x\bigl(\sqrt{\det\gamma}\,E'^x\bigr)=-\pa_A\bigl(\sqrt{\det\gamma}\,E^A\bigr),\qquad E'^x=E^x\text{ at }x=0 .
\end{equation}
Since $(g,F)$ solves \eqref{em} for $x>0$, we have $E'^x=E^x$ there. The Hamiltonian constraint is
\begin{equation}\label{hamilton}
 R(h)+2up+\tfrac12p^2-2|v|^2-|\mathsf S|^2=2\Lambda+2\bigl(|E'|^2+|B|^2\bigr) .
\end{equation}
Since $p\ne0$, this gives
\begin{equation}\label{solveu}
 u=\frac1{2p}\bigl(\rho+2|v|^2-\tfrac12p^2\bigr),\qquad \rho=2\Lambda+2|E'|^2+2|B|^2+|\mathsf S|^2-R(h) .
\end{equation}
The momentum constraints are $\nabla^jK_{ji}-\pa_i\tr K=2T(n,\pa_i)$, where $n$ is the unit normal of $S$. Let $\mathsf k=\frac12\pa_x\gamma$ be the second fundamental form of the surfaces of constant $x$, and let $\nabla^\gamma$ be the connection of $\gamma$ on them. The components $i=x$ and $i=A$ are
\begin{equation}\label{momentum}
\begin{aligned}
 \pa_xp&=\nabla^{\gamma,A}v_A+(u-\tfrac12p)\tr_\gamma\mathsf k-\langle\mathsf k,\mathsf S\rangle_\gamma-2T(n,\pa_x),\\
 \pa_xv_A&=\pa_A\bigl(u+\tfrac12p\bigr)-\nabla^{\gamma,B}\mathsf S_{AB}-(\tr_\gamma\mathsf k)\,v_A+2T(n,\pa_A).
\end{aligned}
\end{equation}
Here $T(n,\pa_i)$ depends only on $h,E',B$. We insert \eqref{solveu}. Then
\[
 \pa_A\bigl(u+\tfrac12p\bigr)=a_0\,\pa_Ap+\frac2p\,v^B\nabla^\gamma_Av_B+\frac1{2p}\,\pa_A\rho ,
\]
and \eqref{momentum} is a closed first order system for $(p,v_A)$, whose coefficients depend on $x,y$. In an orthonormal frame, with $\mathsf v=2v/p$, the symbol of \eqref{momentum} for a covector $\xi$ and a symmetrizer are
\[
 \begin{pmatrix}0&\xi^t\\a_0\xi&\xi\mathsf v^t\end{pmatrix},\qquad
 \begin{pmatrix}a_0&\mathsf v^t\\\mathsf v&I+a_0^{-1}\mathsf v\mathsf v^t\end{pmatrix} .
\]
The product of the second matrix with the first is symmetric. The second matrix is positive definite by \eqref{sign}, since its quadratic form at $(\mathsf a,\mathsf b)\in\R\times\R^2$ is $a_0(\mathsf a+a_0^{-1}\mathsf v\cdot\mathsf b)^2+|\mathsf b|^2$. So \eqref{momentum} is a quasilinear symmetric hyperbolic system in the direction $x$. We solve it on a neighborhood of $x=0$, for both signs of $x$, with the values of $(p,v)$ at $x=0$ as data. For $x>0$ the original $(p,v)$ is a solution, and by uniqueness the new one is equal to it. Altogether we get on $S$, after shrinking it, new fields $K',E'$ such that $(h,K',E',B)$ satisfy all constraints and
\[
 K'=K,\qquad E'=E\qquad\text{for }q\ge\beta .
\]

\emph{Step 3: the evolution.} We solve the gauge-fixed system \eqref{reduced} near $y_0$ with new initial data on $S$. For $\Upsilon'$ we take the value of $\Upsilon$ on $S$. We take its normal derivative such that the second fundamental form is $K'$, the electric field is $E'$, and the gauge conditions $\mathsf W=0$, $\mathsf w=0$ hold. This determines the normal derivative: $K'$ gives it for the six tangential components of the metric, $\mathsf W=0$ for the other four, $E'$ for the three tangential components of $\dot A'$, and $\mathsf w=0$ for the last one. It is equal to that of $\Upsilon$ where $q\geq\beta$. The induced metric and the magnetic field on $S$ do not change, since they depend only on the value of $\Upsilon'$ on $S$. Let $\Upsilon'$ be the solution, and let $g'=\hat g+\dot g'$, $F'=\hat F+d\dot A'$. The constraints and the gauge conditions hold on $S$. So $(g',F')$ solves \eqref{em} in a neighborhood of $y_0$. By Lemma \ref{graph}(2) the past directed causal curves for $g$ from a point to the future of $S$ with $q>\beta$, close to $y_0$, reach $S$ in $q>\beta$. There $\Upsilon$ and $\Upsilon'$ have the same data. By uniqueness $\Upsilon'=\Upsilon$ at such points. We choose for $y_1$ a point on $q=\beta$ to the future of $S$ and close to $y_0$, and for $\mathbb B$ a small ball around it.

\emph{Step 4: derivatives.} The metric and $\dot A$ are of class $C^j$, and $S_0$ is of class $C^{j-2}$. The unit normal of $S_0$ is of class $C^{j-3}$, and so are the coordinates $(x,y)$ as functions on $S$. In these coordinates $h,K,E,B$ have components of class $C^{j-4}$, and $E'^x$ is of class $C^{j-5}$. So $\mathsf k$ and $\nabla^\gamma\mathsf S$ are of class $C^{j-5}$, $\rho$ is of class $C^{j-6}$, and $\pa_A\rho$ is of class $C^{j-7}$. This is the least regular term in \eqref{momentum}. The two-dimensional system \eqref{momentum} therefore has a solution in $H^{j-7}$ in $y$, with $x$-derivatives given by the equation. By Sobolev embedding $(p,v)$ and $u$ are of class $C^{j-9}$. So $K',E'$ are of class $C^{j-9}$ also in the original smooth coordinates of $S$. The data of $\Upsilon'$ are then in $H^{j-8}\times H^{j-9}$ on $S$, and $\Upsilon'$ is of class $C^{j-10}$. So $g'$ and $F'$ are of class $C^{j-11}=C^k$. All Sobolev orders are large enough for the local existence theorems, because $j\ge13$.
\end{proof}

\section{The maximal development}\label{global}

\subsection{The initial data}\label{data}
We complete the initial surface $t_*=0$ of the slab to a closed surface. In the $(t,r)$ space of \eqref{rnds} consider a spacelike curve with arclength $\ell$ and future unit normal $n$, and put $V=n(r)$. The corresponding spherically symmetric surface has the data
\begin{equation}\label{profile}
\begin{gathered}
 h=d\ell^2+r(\ell)^2g_{\Sph},\qquad K=K_1\,d\ell^2+rV\,g_{\Sph},\qquad E=\frac Q{r^2}\,\pa_\ell,\qquad B=0,\\
 V^2=r'^2-\mu(r),\qquad V'=r'K_1,\qquad r''=\tfrac12\mu'(r)+VK_1 .
\end{gathered}
\end{equation}
Conversely, smooth functions $r>0$, $V,K_1$ with the last three relations give data that satisfy the constraints. The relation $V'=r'K_1$ is the momentum constraint, the flux of $E$ is constant, and
\[
 R(h)+(\tr K)^2-|K|^2=-\frac{4r''}r+\frac{2(1-r'^2)}{r^2}+\frac{4K_1V}r+\frac{2V^2}{r^2}=\frac2{r^2}\bigl(1-(r\mu)'\bigr)=2\Lambda+\frac{2Q^2}{r^4} .
\]
Where $r'^2>\mu(r)$ the function $r(\ell)$ can be chosen freely: put $V=\pm(r'^2-\mu)^{1/2}$ and $K_1=(r''-\frac12\mu')/V$, and differentiate $V^2$ to see that $V'=r'K_1$.

Both ends of the arc $t_*=0$ of the slab lie in $\mu<0$, where $V\ne0$. Beyond each end we continue $r(\ell)$ smoothly, inside $\mu<0$, to a function that becomes constant. There $r'^2-\mu>0$, so this gives data. Now reflect: glue two copies of this arc along their constant ends, with $r,V,K_1$ even under the reflections and $E^\ell=Q/r^2$ everywhere. The result is a smooth solution of the constraints on $S^1\times\Sph$ that contains the initial surface of the slab.

The open set of Theorem \ref{main} consists of all smooth data on $S^1\times\Sph$ whose restriction to the initial surface of the slab is close enough in $H^{21}$ to these reference data. It is open and not empty. Let $\Mx$ be the maximal globally hyperbolic development of such data.

\subsection{Developments of parts of the data}
In the previous sections we have constructed solutions in three pieces. The next lemma puts them into $\Mx$. By a \emph{future development} of the data on a spacelike surface $S$ we mean a smooth solution $\Nx$ of \eqref{em} with boundary $S$ that induces these data on $S$, such that $S$ is the past boundary and every past inextendible causal curve in $\Nx$ meets $S$.

\begin{lemma}\label{embed}
Let $S\subset\Mx$ be a spacelike hypersurface that is acausal in $\Mx$, and let $\Nx$ be a future development of the data on $S$. Then the inclusion $S\to\Mx$ extends to an isometric embedding $\Nx\to\Mx$. If $S'\subset\Nx\setminus S$ is acausal in $\Nx$, then its image is acausal in $\Mx$.
\end{lemma}
\begin{proof}
Attach to $\Nx$ a thin past development of the data on $S$. Then $\Nx$ becomes a globally hyperbolic development with Cauchy surface $S$. Exhaust $S$ by compact domains $Z$ with smooth boundary. Every point of $\Nx$ lies in the domain of dependence of $\inte Z$ in $\Nx$ for some $Z$. So it is enough to embed the domain of dependence $\Nx_Z$ of $\inte Z$; the embeddings are unique and fit together.

By a theorem of Bernal and S\'anchez \cite[Theorem 1.1]{BS} there is a spacelike Cauchy surface $\Sigma_Z$ of $\Mx$ that contains $Z$. Let $\Mx_Z$ be the set of points of $\Mx$ all of whose causal curves to $\Sigma_Z$ end in $\inte Z$. It is open, and it is a globally hyperbolic development of the data on $\inte Z$. Let $\widetilde\Mx$ be the maximal development of the data on $\inte Z$. It contains $\Mx_Z$ and $\Nx_Z$. We show that $\widetilde\Mx=\Mx_Z$.

Glue $\Mx$ and $\widetilde\Mx$ along $\Mx_Z$. The result is a Hausdorff space. If not, there is a sequence $z_n\in\Mx_Z$ that converges to $z\in\widetilde\Mx$ and to $z'\in\Mx$, and $z'\notin\Mx_Z$. We may assume that $z_n$ lies to the future of $\Sigma_Z$. Take $z^+$ in $\widetilde\Mx$ slightly to the future of $z$. For large $n$ all past causal curves from $z_n$ meet $\inte Z$ in the compact set $\mathsf Z=J^-_{\widetilde\Mx}(z^+)\cap\inte Z$. This holds in $\widetilde\Mx$, hence in $\Mx_Z$, and hence in $\Mx$, because a past directed curve from $z_n$ cannot leave $\Mx_Z$ before it meets $\inte Z$. Now every point $e$ of $J^-(z')\cap\Sigma_Z$ is a limit of points of $J^-(z_n)\cap\Sigma_Z$. If $z'\in\Sigma_Z$, then $e=z'$ and this is clear. Otherwise follow a causal curve from $z'$ almost to $e$ and then a short timelike curve to $\Sigma_Z$. Its end is close to $e$ and lies in the timelike past of $z'$, hence in that of $z_n$ for large $n$. So $J^-(z')\cap\Sigma_Z\subset\mathsf Z\subset\inte Z$. This means $z'\in\Mx_Z$, a contradiction.

So the glued space is a solution of \eqref{em}. The initial surface $\Sigma$ is a Cauchy surface in it. Indeed, let $\mathsf c$ be an inextendible causal curve in it. If $\mathsf c$ contains a point $z\in\widetilde\Mx\setminus\Mx_Z$ to the future of $\inte Z$, then its past part must meet $\inte Z$, and its future part stays in $\widetilde\Mx\setminus\Mx_Z$, since a past directed curve from a point of $\Mx_Z$ to the future of $\inte Z$ stays in $\Mx_Z$ until it meets $\inte Z$. The same holds with past and future exchanged. So the part of $\mathsf c$ in $\Mx$ is one inextendible causal curve of $\Mx$, and it meets $\Sigma$ exactly once. By the maximality of $\Mx$ the glued space is equal to $\Mx$. Hence $\widetilde\Mx=\Mx_Z$, and $\Nx_Z\subset\Mx_Z$.

For the last statement, suppose that a future directed causal curve in $\Mx$ goes from $e_1$ to $e_2$, two points of $S'$. Follow it from $e_2$ to the past. It stays in $\Nx$ until it meets $S$. If it reaches $e_1$ before, then $S'$ is not acausal in $\Nx$. Otherwise there is $e_3\in S$ with $e_1\le e_3$. But $e_1$ lies in $\Nx\setminus S$, so there is $e_4\in S$ with $e_4<e_1\le e_3$, and $S$ is not acausal in $\Mx$.
\end{proof}

We apply Lemma \ref{embed} three times.
\begin{itemize}
\item $\Nx_1$ is the exterior slab of Proposition \ref{fast} without its lateral faces, with $S$ the open initial surface $t_*=0$ in $\Sigma$. Future directed causal curves near the lateral faces move towards these faces. So past directed curves move away from them and reach $t_*=0$.
\item $\Nx_2$ is the region $\{\mathsf u>\mathsf u_0+\mathsf C(r_A-r)\}$ of Section \ref{passage}, with $S$ the part $\mathsf u>\mathsf u_0$ of $\Sigma_A$. This $S$ is acausal in $\Nx_1$: a future directed causal curve that starts on it moves to later times and to smaller $r$ and never returns, since at late times $-r$ is a time function in the slab near and below $r=r_A$.
\item $\Nx_3=\U\cup\Sigma_q$ is the region of Lemma \ref{graph}, with $S=\Sigma_q=\{q=q_0,\ s<s_0\}$. We take $s_0$ so negative that $\Sigma_q\subset\Nx_2$. It is acausal in $\Nx_2$ because $-r$ is a time function there. Every past causal curve from $\U$ reaches $\Sigma_q$ by Lemma \ref{graph}(2).
\end{itemize}
From now on we regard $\Nx_1,\Nx_2,\Nx_3$ as subsets of $\Mx$.

\subsection{Points near the boundary leave $\Mx$}

\begin{lemma}\label{nolimit}
Let $z_n\in\U$ be a sequence that converges, in the coordinates $(s,q,\vartheta)$, to a point of the hypersurface $q=\beta$ with $s<s_0$. Then no subsequence of $z_n$ converges in $\Mx$.
\end{lemma}
\begin{proof}
Let $\gamma$ be the curve in $\Nx_1$ with constant angle and constant radius $r_B\in(r_e,r_c)$, and let $z_*$ be a late point on it. We show that the Lorentzian distance from $z_*$ to $z_n$ in $\Mx$ tends to infinity. We follow causal curves from $z_n$ to the past.

\emph{From $z_n$ to $\Sigma_q$.} Take the null curve of Lemma \ref{graph}(3). On it $f=q-\beta$ grows towards the past at most like $e^{C_\beta|s|}$. It starts with $f(z_n)\to0$, and it ends on $q=q_0$, where $f\ge\frac12q_0$ if $s_0$ is negative enough. So the parameter $s$ at its end tends to $-\infty$, and $\mathsf u=-(s+q_0)/\kappa$ tends to $+\infty$.

\emph{From $\Sigma_q$ to $\Sigma_A$.} Between these faces $-r$ is a time function on a compact radial interval, and the metric is close to a stationary one. A past directed timelike curve that is normal to the surfaces of constant $r$ reaches $\Sigma_A$ with a bounded change of $\mathsf u$.

\emph{From $\Sigma_A$ to $\gamma$.} On $\Sigma_A$ the difference $\mathsf u-t_*$ is bounded. For the metric \eqref{rnds} use the coordinate $t+r_*$, in which the $(t,r)$ part of the metric is $-\mu\,d(t+r_*)^2+2\,d(t+r_*)\,dr$. The curves with constant angle and $d(t+r_*)=-\varrho\,dr$, with a small constant $\varrho>0$, are timelike and go from $r_B$ through the event horizon to $r_A$. On the sphere $r=r_B$ one can change the angle along a timelike curve in a bounded time. So every late point of $\Sigma_A$ can be reached from $\gamma$ by a timelike curve that takes a bounded time $t_*$. The curves are timelike with a uniform margin. So the same is true for $g_b$ with $b$ close to $b_0$ and for our metric at late times.

Together we get a causal curve from a point of $\gamma$ with $t_*=\mathsf t_n\to\infty$ to $z_n$. The part of $\gamma$ from $z_*$ to this point has a length that tends to infinity. This proves the claim on the distance.

Now suppose that a subsequence of $z_n$ converges to $z\in\Mx$. Take $z^+$ in the timelike future of $z$. For large $n$ the point $z_n$ lies in the past of $z^+$, so the distance from $z_*$ to $z^+$ is infinite. But in a globally hyperbolic spacetime the Lorentzian distance between two points is finite \cite[Chapter 14]{ON}.
\end{proof}

\subsection{End of the proof of Theorem \ref{main}}
We make the choices of Section \ref{order}. Let $j=k+11$ and let $N_j$ be the universal number of Lemmas \ref{past} and \ref{graph}. By \eqref{kappa} we can choose $\delta$ such that $c\,\eps^2/\kappa_i\ge N_j+2$ for all small $\eps$. Then we choose $\eps\le\eps_0(\delta)$, and the neighborhood of the data in Section \ref{data} so small that $b$ is close to $b_0$. Then $N=c\,\eps^2/\kappa_i(b)>N_j$ for all data in the neighborhood.

Let $\mathbb B$, $y_1$ and $(g',F')$ be as in Proposition \ref{cross}. We may assume that $\mathbb B\cap\{q>\beta\}\subset\U$, and that this set is connected. Glue $\mathbb B$ to $\Mx$ along $\mathbb B\cap\{q>\beta\}$, which is an open subset of both. We call the result $\Mx'$. The coordinate change on the overlap is smooth, since the coordinates $(s,q,\vartheta)$ are smooth coordinates on $\U\subset\Mx$.

The space $\Mx'$ is Hausdorff. Otherwise there is a sequence in the overlap that converges to a point $z\in\Mx$ and to a point $z'\in\mathbb B$ outside the overlap. Then $z'$ lies on $q=\beta$, and this contradicts Lemma \ref{nolimit}. So $\Mx'$ is a connected Lorentzian manifold with metric and two-form of class $C^k$, and \eqref{em} holds on both parts. It contains $\Mx$ as a proper open subset. The vector field $T=\pa_s-\frac12\pa_q$ is future timelike, and $\pa_s\beta$ is small, so its integral curve through $y_1$ goes from $q>\beta$ to $q<\beta$ and leaves $\Mx$ to the future. At the end we undo the duality rotation, which preserves \eqref{em} and the regularity, and the scaling of length. This proves Theorem \ref{main}. \qed

\section{Further remarks}\label{remarks}

\subsection*{What stays open}
The energy estimate of Section \ref{interior} for $j$ derivatives allows a growth at the rate $N_j\kappa_i$, and $N_j$ grows with $j$ in our proof. So for a fixed black hole the method gives a finite regularity. It does not decide whether there is an open set of data with $C^\infty$ extensions. We do not treat the full range of parameters in which \cite{DRS} predict a violation. In vacuum the three horizons can nearly coincide only for rapidly rotating black holes, and the stability theorem that we quote is for small angular momentum. Moreover, linear analysis suggests that the formulation of Christodoulou is respected near Kerr--de Sitter black holes, see \cite[Section 1]{DRS}. For $\Lambda=0$ perturbations decay only like a power of time, and the argument has no starting point.

\subsection*{The role of the matter model}
The same argument does not apply if a scalar field is added. A spherically symmetric massless scalar wave has the potential $\mathcal V=\mu'/r$ in \eqref{radial}. This tends to zero with $\eps$, so Lemma \ref{bar} says nothing about it. The Einstein--Maxwell system has no such waves. This is why the polar dipole in Section \ref{dipole} needs care: there the equation of a spherically symmetric scalar wave does occur, but only in the gauge.

\subsection*{Non-uniqueness}
Our construction does not single out one extension. In Step 2 of Section \ref{across} the quantities that we keep for $x<0$ could be chosen differently there. We expect that this gives extensions that are not isometric to each other, which is the loss of determinism that the conjecture was meant to exclude. We do not prove this.

\section*{Acknowledgments}
This work was produced with material assistance from Beyond, a research system operated by Nth Research Collective. Beyond assisted with the search for the argument, the development and checking of the proofs, the search of the literature and the text. The author accepts full responsibility for all mathematical claims and proofs. This preprint has not been peer reviewed.


\begin{thebibliography}{CCDHJ}
\small
\bibitem[BH]{BH} J.-F. Bony, D. H\"afner, \emph{Decay and non-decay of the local energy for the wave equation on the de Sitter--Schwarzschild metric}, Comm. Math. Phys. 282 (2008), 697--719; \arx{0706.0350}.
\bibitem[BS]{BS} A. N. Bernal, M. S\'anchez, \emph{Further results on the smoothability of Cauchy hypersurfaces and Cauchy time functions}, Lett. Math. Phys. 77 (2006), 183--197; \arx{gr-qc/0512095}.
\bibitem[Ca]{Ca} A. Canli, \emph{The slowly decaying quasinormal modes of near-extremal Reissner--Nordstr\"om--de Sitter black holes}, preprint, version 1.0, 26 December 2026, \href{https://github.com/arhancanli/quantavane-near-extremal-censorship}{github.com/arhancanli/quantavane-near-extremal-censorship}.
\bibitem[CB]{CB} Y. Choquet-Bruhat, \emph{General Relativity and the Einstein Equations}, Oxford University Press, 2009.
\bibitem[CBG]{CBG} Y. Choquet-Bruhat, R. Geroch, \emph{Global aspects of the Cauchy problem in general relativity}, Comm. Math. Phys. 14 (1969), 329--335.
\bibitem[CGNS]{CGNS} J. L. Costa, P. M. Gir\~ao, J. Nat\'ario, J. D. Silva, \emph{On the occurrence of mass inflation for the Einstein--Maxwell--scalar field system with a cosmological constant and an exponential Price law}, Comm. Math. Phys. 361 (2018), 289--341; \arx{1707.08975}.
\bibitem[Co]{Co} D. Coates, \emph{Static Einstein--Maxwell spectral escape at the ultracold Reissner--Nordstr\"om--de Sitter boundary}, Zenodo, 21 June 2026, \href{https://doi.org/10.5281/zenodo.20788538}{doi:10.5281/zenodo.20788538}.
\bibitem[Co2]{Co2} D. Coates, \emph{Four roots and a centre}, Zenodo, 2 December 2026, \href{https://doi.org/10.5281/zenodo.24734159}{doi:10.5281/zenodo.24734159}.
\bibitem[Co3]{Co3} D. Coates, \emph{Waves at the triple horizon: scalar resonances in ultracold Kerr--Newman--de Sitter}, Zenodo, 29 September 2026, \href{https://doi.org/10.5281/zenodo.23043429}{doi:10.5281/zenodo.23043429}.
\bibitem[CCDHJ]{CCDHJ} V. Cardoso, J. L. Costa, K. Destounis, P. Hintz, A. Jansen, \emph{Quasinormal modes and strong cosmic censorship}, Phys. Rev. Lett. 120 (2018), 031103; \arx{1711.10502}.
\bibitem[DDS]{DDS} A. Davey, O. J. C. Dias, D. Sola Gil, \emph{Strong cosmic censorship in Kerr--Newman--de Sitter}, J. High Energy Phys. 2024, no. 7, 113; \arx{2404.03724}.
\bibitem[DF]{DF} G. Dotti, J. M. Fern\'andez T\'io, \emph{Black hole nonmodal linear stability: Even perturbations in the Reissner--Nordstr\"om case}, Phys. Rev. D 101 (2020), 024034; \arx{1911.04562}.
\bibitem[DL]{DL} M. Dafermos, J. Luk, \emph{The interior of dynamical vacuum black holes I: The $C^0$-stability of the Kerr Cauchy horizon}, Ann. of Math. 202 (2025), 309--630; \arx{1710.01722}.
\bibitem[DLMF]{DLMF} \emph{NIST Digital Library of Mathematical Functions}, \href{https://dlmf.nist.gov/}{https://dlmf.nist.gov}, Chapter 10, F. W. J. Olver and L. C. Maximon, Bessel functions.
\bibitem[DRS]{DRS} O. J. C. Dias, H. S. Reall, J. E. Santos, \emph{Strong cosmic censorship: taking the rough with the smooth}, J. High Energy Phys. 2018, no. 10, 001; \arx{1808.02895}.
\bibitem[DSR]{DSR} M. Dafermos, Y. Shlapentokh-Rothman, \emph{Rough initial data and the strength of the blue-shift instability on cosmological black holes with $\Lambda>0$}, Class. Quantum Grav. 35 (2018), 195010; \arx{1805.08764}.
\bibitem[Dy]{Dy} S. Dyatlov, \emph{Spectral gaps for normally hyperbolic trapping}, Ann. Inst. Fourier 66 (2016), 55--82; \arx{1403.6401}.
\bibitem[Ga]{Ga} D. Garman, \emph{Reissner--Nordstrom--de Sitter coupled electromagnetic-gravitational QNMs and strong cosmic censorship}, Zenodo, 30 November 2026, \href{https://doi.org/10.5281/zenodo.24699726}{doi:10.5281/zenodo.24699726}.
\bibitem[Gw]{Gw} B. Gwak, \emph{Geometrically induced semiclassical limit for quasinormal modes and greybody factors in higher-dimensional near-ultracold spacetimes}, \arx{2610.28367}.
\bibitem[H]{H} P. Hintz, \emph{Non-linear stability of the Kerr--Newman--de Sitter family of charged black holes}, Ann. PDE 4 (2018), Art. 11; \arx{1612.04489v2}.
\bibitem[Hn]{Hn} P. Hintz, \emph{Quasinormal modes of near-extremal Reissner--Nordstr\"om--de Sitter spacetimes}, \arx{2504.01734}.
\bibitem[HKM]{HKM} T. J. R. Hughes, T. Kato, J. E. Marsden, \emph{Well-posed quasi-linear second-order hyperbolic systems with applications to nonlinear elastodynamics and general relativity}, Arch. Rational Mech. Anal. 63 (1977), 273--294.
\bibitem[HT]{HT} P. Hintz, \emph{Resonance expansions for tensor-valued waves on asymptotically Kerr--de Sitter spaces}, J. Spectr. Theory 7 (2017), 519--557; \arx{1502.03183}.
\bibitem[HV]{HV} P. Hintz, A. Vasy, \emph{The global non-linear stability of the Kerr--de Sitter family of black holes}, Acta Math. 220 (2018), 1--206; \arx{1606.04014}.
\bibitem[HVq]{HVq} P. Hintz, A. Vasy, \emph{Global analysis of quasilinear wave equations on asymptotically Kerr--de Sitter spaces}, Int. Math. Res. Not. IMRN 2016, no. 17, 5355--5426; \arx{1404.1348}.
\bibitem[HVw]{HVw} P. Hintz, A. Vasy, \emph{Analysis of linear waves near the Cauchy horizon of cosmological black holes}, J. Math. Phys. 58 (2017), 081509; \arx{1512.08004}.
\bibitem[KI]{KI} H. Kodama, A. Ishibashi, \emph{Master equations for perturbations of generalised static black holes with charge in higher dimensions}, Prog. Theor. Phys. 111 (2004), 29--73; \arx{hep-th/0308128}.
\bibitem[LZCCN]{LZCCN} R. Luna, M. Zilh\~ao, V. Cardoso, J. L. Costa, J. Nat\'ario, \emph{Strong cosmic censorship: the nonlinear story}, Phys. Rev. D 99 (2019), 064014; \arx{1810.00886}.
\bibitem[Ne]{Ne} Neko2333OWO, \emph{A certified spectral gap and the failure of strong cosmic censorship for linear waves on an explicit Reissner--Nordstr\"om--de Sitter black hole}, Zenodo, 16 November 2026, \href{https://doi.org/10.5281/zenodo.24285821}{doi:10.5281/zenodo.24285821}.
\bibitem[ON]{ON} B. O'Neill, \emph{Semi-Riemannian Geometry with Applications to Relativity}, Academic Press, 1983.
\bibitem[Pen]{Pen} R. Penrose, \emph{Singularities of spacetime}, in: N. R. Lebovitz, W. H. Reid, P. O. Vandervoort (eds.), Theoretical Principles in Astrophysics and Relativity, University of Chicago Press, 1978, 217--243.
\bibitem[Pe1]{Pe1} M. Perreault, \emph{A quasinormal-mode free strip and linear scalar strong cosmic censorship on an open family of Reissner--Nordstr\"om--de Sitter black holes}, Zenodo, version 1.0.2, 24 December 2026, \href{https://doi.org/10.5281/zenodo.25613655}{doi:10.5281/zenodo.25613655}.
\bibitem[Pe2]{Pe2} M. Perreault, \emph{Coupled gravito-electromagnetic quasinormal modes and linearized strong cosmic censorship on Reissner--Nordstr\"om--de Sitter black holes}, Zenodo, 26 December 2026, \href{https://doi.org/10.5281/zenodo.25643786}{doi:10.5281/zenodo.25643786}.
\bibitem[Ra]{Ra} I. R\'acz, \emph{Constraints as evolutionary systems}, Class. Quantum Grav. 33 (2016), 015014; \arx{1508.01810}.
\bibitem[Ros]{Ros} F. Rossetti, \emph{Strong cosmic censorship for the spherically symmetric Einstein--Maxwell--charged-Klein--Gordon system with positive $\Lambda$: stability of the Cauchy horizon and $H^1$ extensions}, Ann. Henri Poincar\'e 26 (2025), 675--753; \arx{2309.14420}.
\bibitem[Sa]{Sa} S. Sarkar, S. Gera, A. Chowdhury, C. Singha, S. M. Dasan, S. Chakraborty, \emph{Quasinormal modes of Kerr--Newman--de Sitter black holes: linear stability and strong cosmic censorship conjecture}, \arx{2611.09606}.
\bibitem[SBZ]{SBZ} A. S\'a Barreto, M. Zworski, \emph{Distribution of resonances for spherical black holes}, Math. Res. Lett. 4 (1997), 103--121; \href{https://doi.org/10.4310/MRL.1997.v4.n1.a10}{doi:10.4310/MRL.1997.v4.n1.a10}.
\bibitem[Va]{Va} A. Vasy, \emph{Microlocal analysis of asymptotically hyperbolic and Kerr--de Sitter spaces} (with an appendix by S. Dyatlov), Invent. Math. 194 (2013), 381--513; \arx{1012.4391}.
\bibitem[VdM]{VM} M. Van de Moortel, \emph{The strong cosmic censorship conjecture}, C. R. M\'ecanique 353 (2025), 415--454; \arx{2501.13180}.
\end{thebibliography}
\end{document}